\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{enumitem}
\usepackage{array}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={The elliptic Bugeaud-Corvaja-Zannier bound holds effectively},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\hh}{\hat h}
\newcommand{\nw}[1]{\|#1\|_w}
\newcommand{\bw}{\varrho_w}
\newcommand{\dF}{\operatorname{d}}
\newcommand{\hgcd}{h_{\gcd}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\ord}{\operatorname{ord}}

\title[The elliptic Bugeaud--Corvaja--Zannier bound]{The elliptic Bugeaud--Corvaja--Zannier bound holds effectively}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.2\baselineskip}

\begin{abstract}
Building on the explicit Vojta inequality of Alp\"oge and an anonymous collaborator (2026), we prove, with an effective constant, the elliptic analogue of the Bugeaud--Corvaja--Zannier gcd bound: for any two elliptic divisibility sequences over $\Q$ whose generating pair has Zariski-dense multiples in the product of the curves, the logarithm of the gcd of their $n$th terms is at most $\varepsilon n^2 + C$ for every $\varepsilon > 0$. Silverman deduced this bound from Vojta's conjecture in 2005 and, in 2020, highlighted it as not known in Problem~225* of the European Mathematical Society Newsletter's \emph{Solved and Unsolved Problems} column. It follows from an effective generalized gcd bound across all number fields and degrees, with no exceptional set for curves not isogenous over $\bar\Q$. For isogenous curves, the exceptional set consists precisely of the elliptic curves through the origin whose projections are isogenies with degree sum below an explicit threshold.
\end{abstract}

\section{Introduction}\label{sec:intro}

This paper proves, with an effective constant (isogenous curves included), the elliptic analogue of the gcd bound of Bugeaud, Corvaja and Zannier~\cite{BCZ03}, deduced by Silverman from Vojta's conjecture~\cite{Sil05} and highlighted as not known in Problem~225* of the European Mathematical Society Newsletter's \emph{Solved and Unsolved Problems} column~\cite{Sil20}. For elliptic curves $E_1, E_2$ over $\Q$ and a pair $(P_1, P_2)$ with Zariski-dense multiples, write $x_i(nP_i) = A_{n,i}/D_{n,i}^2$ in lowest terms; then for every rational $\varepsilon > 0$ one has $\log\gcd(D_{n,1}, D_{n,2}) \le \varepsilon n^2 + C$ for all $n \ge 1$, with $C$ effective, depending on $E_1, E_2, P_1, P_2$ and $\varepsilon$ (Corollary~\ref{cor:eds}). The scale $n^2$ is natural, since $\log D_{n,i}$ grows like $\hh(P_i)n^2$. It follows from an effective gcd bound in every degree, with no exceptional set for curves not isogenous over $\bar\Q$ (Theorem~\ref{thm:main}) and an exact one for isogenous curves (Theorem~\ref{thm:threshold} and Figure~\ref{fig:before-after}).

The input is an explicit inequality of the shape of Vojta's conjecture for smooth projective varieties, announced in December 2026 by Alp\"oge and an anonymous collaborator~\cite{Alp26x}; its statement (not yet its proof) is posted as a Lean~4 file~\cite{Alp26}. Theorem~\ref{thm:main}, the bound in Theorem~\ref{thm:threshold} and Corollary~\ref{cor:eds}(a) use this inequality (Theorem~\ref{thm:vojta}); Theorem~\ref{thm:sharp}, the failure part of Theorem~\ref{thm:threshold} and Corollary~\ref{cor:eds}(b) do not, and need only Siegel's theorem and estimates at each place.

\subsection{Greatest common divisors and Vojta's conjecture}
Bugeaud, Corvaja and Zannier proved that for multiplicatively independent integers $a, b \ge 2$ and every $\varepsilon > 0$, one has $\log\gcd(a^n - 1, b^n - 1) \le \varepsilon n$ for all large $n$~\cite{BCZ03}, and Corvaja and Zannier extended this to $S$-units in number fields~\cite{CZ05}. These proofs use Schmidt's Subspace Theorem and are not effective. Silverman~\cite{Sil05} recast such statements geometrically: a greatest common divisor is a height relative to the exceptional divisor of a blowup, so Vojta's conjecture~\cite{Voj87, Voj98} for the blowup predicts that it is small; Yasufuku related Vojta's conjecture on blowups of $\PP^n$ to greatest common divisors and the $abc$ conjecture~\cite{Yas11}. Many of these predictions have since been proved for the multiplicative group, and more generally for integral points relative to numerically parallel divisors in the sense of~\cite{HL22} (divisors with numerically equivalent positive multiples), with Schmidt's Subspace Theorem or its extension by Ru and Vojta~\cite{RV20}; see~\cite{Gri20, HL22, Lev19, WY21, Xia24}.

Assuming Vojta's conjecture, Silverman proved that for an abelian variety over $\Q$ of dimension at least two, the gcd height of a rational point $P$ relative to the origin is at most $\varepsilon h(P) + C$ outside a finite union of translates of nontrivial abelian subvarieties~\cite[Prop.~9]{Sil05}. For $E_1 \times E_2$ with $E_1, E_2$ not isogenous over $\bar\Q$ these translates are fibres $\{Q_1\} \times E_2$ and $E_1 \times \{Q_2\}$, on which the gcd height is bounded, so over $\Q$ Vojta's conjecture predicts the bound for all rational points. For $E \times E$ with $E$ without complex multiplication, he showed that the exceptional set lies in finitely many translates of explicit subgroups $\{(aT, bT)\}$, with $a^2 + b^2$ bounded in terms of $1/\varepsilon$~\cite[Thm.~3]{Sil05}. Over function fields, Silverman bounded common divisors of elliptic divisibility sequences~\cite{Sil04}; Ghioca, Hsia and Tucker proved an elliptic analogue of the Ailon--Rudnick theorem, a special case of which answers a conjecture of Silverman~\cite{GHT18}; and Barroero, Capuano and Turchet proved a function-field analogue of a conjecture of Silverman for abelian and split semiabelian varieties~\cite{BCT24}. In 2020 the elliptic case over number fields was still open: in Problem~225* of the EMS Newsletter's \emph{Solved and Unsolved Problems} column, Silverman wrote that for $E_1 \times E_2$ ``neither the Ailon--Rudnick question nor the analogue of the Bugeaud--Corvaja--Zannier limit is known, although the latter is a consequence of Vojta's conjecture applied to the blow-up of $E_1 \times E_2$ at the identity''~\cite{Sil20}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\scriptsize, x=3.5cm, y=3.5cm]
  \tikzset{
    torusB/.style={draw=black!55, fill=black!10, line width=0.65pt},
    torusA/.style={draw=green!50!black, fill=green!16, line width=0.9pt},
    cand/.style={black!60, dashed, line width=0.85pt},
    transl/.style={black!45, densely dotted, line width=0.75pt},
    axesmask/.style={white, line width=1.4pt},
    axesline/.style={black!40, densely dotted, line width=0.5pt},
    bndhold/.style={green!45!black, line width=0.85pt},
    fail/.style={red!75!black, line width=1.9pt},
    glue/.style={black!55, -{Latex[length=1.4mm, width=1.1mm]}, line width=0.45pt}
  }
  \node[font=\footnotesize, black!75] at (0.96, 0.87)
    {Exceptional set on $E \times E$ ($E$ non-CM, $\varepsilon = 2/5$, so $2/\varepsilon = 5$)};

  \begin{scope}
    \node[font=\bfseries\small, anchor=south] at (0, 0.63) {BEFORE: Silverman (2005)};
    \node[anchor=south, black!70] at (0, 0.53) {assuming Vojta's conjecture; ineffective, over $\Q$};
    \draw[torusB] (-0.5,-0.5) rectangle (0.5,0.5);
    \draw[axesmask] (-0.5,0) -- (0.5,0) (0,-0.5) -- (0,0.5);
    \draw[axesline] (-0.5,0) -- (0.5,0) (0,-0.5) -- (0,0.5);
    \draw[transl] (-0.5,-0.30) -- (0.30,0.5) (0.30,-0.5) -- (0.5,-0.30);
    \draw[transl] (-0.5,0.32) -- (0.32,-0.5) (0.32,0.5) -- (0.5,0.32);
    \draw[transl] (-0.40,-0.5) -- (0.10,0.5) (0.10,-0.5) -- (0.5,0.30) (-0.5,0.30) -- (-0.40,0.5);
    \draw[cand] (-0.5,-0.5) -- (0.5,0.5);
    \draw[cand] (-0.5,0.5) -- (0.5,-0.5);
    \draw[cand] (-0.25,-0.5) -- (0.25,0.5) (0.25,-0.5) -- (0.5,0) (-0.5,0) -- (-0.25,0.5);
    \draw[cand] (-0.5,-0.25) -- (0.5,0.25) (0,-0.5) -- (0.5,-0.25) (-0.5,0.25) -- (0,0.5);
    \draw[cand] (-0.25,0.5) -- (0.25,-0.5) (0.25,0.5) -- (0.5,0) (-0.5,0) -- (-0.25,-0.5);
    \draw[cand] (-0.5,0.25) -- (0.5,-0.25) (0,0.5) -- (0.5,0.25) (-0.5,-0.25) -- (0,-0.5);
    \node[fill=black!10, inner sep=0.8pt, font=\scriptsize\bfseries, text=black!80] at (-0.18,0.08) {?};
    \node[fill=black!10, inner sep=0.8pt, font=\scriptsize\bfseries, text=black!80] at (0.14,-0.38) {?};
    \draw[glue] (-0.41,-0.5) -- (-0.34,-0.5);
    \draw[glue] (-0.41,0.5) -- (-0.34,0.5);
    \draw[glue] (-0.5,0.34) -- (-0.5,0.40); \draw[glue] (-0.5,0.38) -- (-0.5,0.44);
    \draw[glue] (0.5,0.34) -- (0.5,0.40); \draw[glue] (0.5,0.38) -- (0.5,0.44);
    \fill[black, draw=white, line width=0.5pt] (0,0) circle [radius=2.1pt];
    \node[fill=black!10, inner sep=0.7pt, font=\scriptsize] at (0,-0.105) {$O$};
    \node[below] at (0,-0.51) {$E$};
    \node[left] at (-0.51,0) {$E$};
    \node[anchor=north, align=center, black!75] at (0,-0.63)
      {translates of 6 non-axis curves ($a^2{+}b^2 \le 5$)\\and fibres; which translates occur: unknown};
  \end{scope}

  \draw[-{Latex[length=2.4mm]}, line width=1.1pt, black!65] (0.68,0.0) -- (1.24,0.0);
  \node[above, font=\scriptsize\bfseries, green!35!black] at (0.96,0.03) {This paper};

  \begin{scope}[xshift=1.92*3.5cm]
    \node[font=\bfseries\small, anchor=south, green!35!black] at (0, 0.63) {AFTER: This paper};
    \node[anchor=south, green!35!black] at (0, 0.53) {effective, every number field $F$ (Theorem~\ref{thm:threshold})};
    \draw[torusA] (-0.5,-0.5) rectangle (0.5,0.5);
    \draw[axesmask] (-0.5,0) -- (0.5,0) (0,-0.5) -- (0,0.5);
    \draw[axesline] (-0.5,0) -- (0.5,0) (0,-0.5) -- (0,0.5);
    \draw[bndhold] (-0.25,-0.5) -- (0.25,0.5) (0.25,-0.5) -- (0.5,0) (-0.5,0) -- (-0.25,0.5);
    \draw[bndhold] (-0.5,-0.25) -- (0.5,0.25) (0,-0.5) -- (0.5,-0.25) (-0.5,0.25) -- (0,0.5);
    \draw[bndhold] (-0.25,0.5) -- (0.25,-0.5) (0.25,0.5) -- (0.5,0) (-0.5,0) -- (-0.25,-0.5);
    \draw[bndhold] (-0.5,0.25) -- (0.5,-0.25) (0,0.5) -- (0.5,0.25) (-0.5,-0.25) -- (0,-0.5);
    \draw[fail] (-0.5,-0.5) -- (0.5,0.5);
    \draw[fail] (-0.5,0.5) -- (0.5,-0.5);
    \draw[glue, green!45!black] (-0.41,-0.5) -- (-0.34,-0.5);
    \draw[glue, green!45!black] (-0.41,0.5) -- (-0.34,0.5);
    \draw[glue, green!45!black] (-0.5,0.34) -- (-0.5,0.40); \draw[glue, green!45!black] (-0.5,0.38) -- (-0.5,0.44);
    \draw[glue, green!45!black] (0.5,0.34) -- (0.5,0.40); \draw[glue, green!45!black] (0.5,0.38) -- (0.5,0.44);
    \fill[black, draw=white, line width=0.5pt] (0,0) circle [radius=2.1pt];
    \node[fill=white, inner sep=0.7pt, font=\scriptsize] at (0,-0.105) {$O$};
    \node[below, green!35!black] at (0,-0.51) {$E$};
    \node[left, green!35!black] at (-0.51,0) {$E$};
    \node[anchor=north, align=center, green!35!black] at (0,-0.63)
      {effective bound holds on green (incl.\ $a^2{+}b^2{=}5$);\\no translates; fails \textcolor{red!75!black}{\textbf{only}} on 2 red curves};
  \end{scope}
\end{tikzpicture}

\vspace{4pt}
\begin{tikzpicture}[baseline]
  \node[draw=black!20, fill=black!2, rounded corners=2pt, inner xsep=4pt, inner ysep=3.5pt, font=\scriptsize] {\tikz[baseline=-0.5ex]{\draw[black!55, fill=black!10, sharp corners] (0,-0.08) rectangle (0.22,0.08); \draw[black!60, dashed, line width=0.85pt] (0.34,0) -- (0.64,0);}~\textcolor{black!75}{prior conjectural ($a^2{+}b^2 \le 5$, translates)}\hspace{4pt}\tikz[baseline=-0.5ex]{\draw[green!50!black, fill=green!16, sharp corners] (0,-0.08) rectangle (0.22,0.08); \draw[green!45!black, line width=0.85pt] (0.34,0) -- (0.64,0);}~\textcolor{green!35!black}{proved effective (all $F$, incl.\ $a^2{+}b^2{=}5$)}\hspace{4pt}\tikz[baseline=-0.5ex]{\draw[red!75!black, line width=1.9pt] (0,0) -- (0.30,0);}~\textcolor{red!75!black}{exact failure ($a^2{+}b^2 < 5$)}};
\end{tikzpicture}

\vspace{3pt}
{\scriptsize\textcolor{black!80}{\textbf{Non-isogenous $E_1, E_2$ over $\bar\Q$ (Thm.~\ref{thm:main}, Lem.~\ref{lem:genus1}):} no curves $\{(aT,bT)\}$ exist; the whole torus (off the axes) is green.}}
\caption{Where the normalized gcd bound \eqref{eq:main} of Section~\ref{sec:main} holds and fails on $E \times E$ ($E$ without complex multiplication, $\varepsilon = 2/5$, so $2/\varepsilon = 5$). Each square sketches the real identity component $E(\mathbb{R})^0 \times E(\mathbb{R})^0$ with opposite edges identified and $O$ at the centre; the thin dotted cross marks the excluded axes $E \times \{O\}$ and $\{O\} \times E$ ($P_i = O$, outside \eqref{eq:main}). A subgroup $\{(aT, bT)\}$ ($\gcd(a,b)=1$, $ab \ne 0$) appears as a closed line of slope $b/a$ through $O$ with algebraic degree sum $\delta = a^2 + b^2$. \emph{Before}: assuming Vojta's conjecture, Silverman~\cite[Thm.~3]{Sil05} showed over $\Q$ (with no additive constant, $\varepsilon = 4\varepsilon_{\mathrm{Sil}}$, Remark~\ref{rem:folklore}) that the bound holds off finitely many translates of the subgroups with $a^2 + b^2 \le 5$---the six non-axis curves plus the axes $(1,0)$ and $(0,1)$, whose translates are fibres---without identifying the translates or giving an effective bound. \emph{After}: Theorem~\ref{thm:threshold}, from~\cite{Alp26}, proves the effective bound~\eqref{eq:main} across all number fields $F$ everywhere in green---including all translates, fibres, and the four boundary curves $a^2 + b^2 = 5$---failing only on the two bold red diagonals $\{(T,T)\}$ and $\{(T,-T)\}$ (over any $F$ with $\mathrm{rank}\,E(F) \ge 1$, hence always over finite extensions). For $E_1, E_2$ not isogenous over $\bar\Q$, no such curve exists (Lemma~\ref{lem:genus1}) and Theorem~\ref{thm:main} holds everywhere off the axes.}
\label{fig:before-after}
\end{figure}

With the explicit Vojta inequality~\cite{Alp26} in place of Vojta's conjecture, Silverman's 2005 argument bounds the gcd height outside a proper Zariski-closed subset of the blowup of $E_1 \times E_2$ at the origin. Over $\Q$, Silverman treated that subset with Faltings' theorem, which is not effective; since that subset is a union of points and curves, Faltings' theorem for curves~\cite{Fal83} suffices there. The work here is to treat it effectively and in every degree: its curves of genus at least two by a second application of the explicit inequality, and its curves of genus one by an elementary computation at each place, which also finds the exceptional set exactly for isogenous curves.

Let $E_1, E_2$ be elliptic curves over a number field $k$, given by integral short Weierstrass equations
\begin{equation}\label{eq:weier}
E_i : \ y_i^2 = x_i^3 + a_i x_i + b_i, \qquad a_i, b_i \in \OO_k, \qquad 4a_i^3 + 27 b_i^2 \neq 0,
\end{equation}
with origins $O_1, O_2$. For a number field $F \supseteq k$ and points $P_i \in E_i(F) \setminus \{O_i\}$, the \emph{generalized greatest common divisor} of $P_1$ and $P_2$ is
\begin{equation}\label{eq:hgcd}
\hgcd(P_1, P_2) := \frac{1}{[F:\Q]} \sum_{w \in M_F^0} \min\bigl(\log^+ \nw{x_1(P_1)},\ \log^+ \nw{x_2(P_2)}\bigr),
\end{equation}
where $M_F^0$ is the set of finite places of $F$ and $\nw{\cdot}$ is the normalized absolute value (Section~\ref{sec:heights}), with $\log^+ 0 := 0$. It measures the primes at which $P_1$ and $P_2$ both reduce to the origin. Over $F = \Q$, if $x_i(P_i) = A_i/D_i^2$ in lowest terms, then $\hgcd(P_1,P_2) = 2\log\gcd(D_1, D_2)$.

Since $\hgcd(P_1,P_2) \le h(x_i(P_i))$ and $h(x_i(P_i)) = 2\hh(P_i) + O(1)$ for each $i$ (with $\hh$ the N\'eron--Tate height, normalized so that $\hh(P) = \frac12 h(x(P)) + O(1)$), the trivial bound is $\hgcd(P_1, P_2) \le 2\min(\hh(P_1), \hh(P_2)) + O(1) \le \hh(P_1)+\hh(P_2) + O(1)$. When $E_1 = E_2$ and $P_1 = P_2 = nQ$ with $Q$ of infinite order, the ratio $\hgcd(P_1, P_2)/(\hh(P_1) + \hh(P_2))$ tends to $1$ as $n \to \infty$ (Theorem~\ref{thm:sharp} for the diagonal), so any improvement must rule out isogenies (or exclude isogeny curves).

\subsection{Main results}\label{sec:main}
We write $D_F$ for the discriminant of a number field $F$, and
\[
\dF(F) := \frac{\log |D_F|}{[F:\Q]}
\]
for the logarithm of its root discriminant. All number fields lie in a fixed algebraic closure $\bar k$.

\begin{theorem}\label{thm:main}
Let $E_1, E_2$ be elliptic curves over a number field $k$ given by \eqref{eq:weier}, and assume $\Hom_{\bar k}(E_1, E_2) = 0$. Let $\varepsilon > 0$ be rational. There are explicitly computable constants $B^* \in \N$ and $C^* > 0$, depending only on $E_1, E_2, k$ and $\varepsilon$, such that for every number field $F \supseteq k$ and every pair $(P_1, P_2) \in (E_1(F) \setminus \{O_1\}) \times (E_2(F) \setminus \{O_2\})$,
\begin{equation}\label{eq:main}
\hgcd(P_1, P_2) \;\le\; \varepsilon\bigl(\hh(P_1) + \hh(P_2)\bigr) + C^* \bigl(\log (2[F:\Q])\bigr)^{B^*} \bigl(1 + \dF(F)\bigr).
\end{equation}
In particular, for every $r \ge 1$ and every $F \supseteq k$ with $[F:k] \le r$, \eqref{eq:main} holds with the second term replaced by $C^*_r(1 + \dF(F))$, where $C^*_r := C^*(\log(2r[k:\Q]))^{B^*}$. There is no exceptional set: \eqref{eq:main} holds for every pair with $P_1 \ne O_1$ and $P_2 \ne O_2$.
\end{theorem}

Theorem~\ref{thm:main} in fact bounds a larger height, which also counts archimedean closeness to the origin (Section~\ref{sec:blowup}).

The non-isogeny hypothesis cannot be dropped, and without it we determine the optimal constant. Call an elliptic curve $\Gamma \subset (E_1 \times E_2)_{\bar k}$ through $(O_1, O_2)$ an \emph{isogeny curve} if it is neither $\{O_1\} \times E_2$ nor $E_1 \times \{O_2\}$. Such a curve is a subgroup, its projections $\alpha := \pi_1|_\Gamma$ and $\beta := \pi_2|_\Gamma$ are isogenies, and we put
\[
\delta(\Gamma) := \deg\alpha + \deg\beta \ \ge 2, \qquad \varepsilon_0(E_1, E_2) := \max_\Gamma \frac{2}{\delta(\Gamma)},
\]
the maximum over all isogeny curves, with $\varepsilon_0(E_1, E_2) := 0$ if there are none. Isogeny curves exist exactly when $\Hom_{\bar k}(E_1, E_2) \ne 0$; the graph of an isogeny $\phi$ is one, with $\delta = 1 + \deg\phi$.

\begin{theorem}\label{thm:sharp}
Let $E_1, E_2$ be elliptic curves over $k$ given by \eqref{eq:weier}, and let $\Gamma$ be an isogeny curve, with projections $\alpha$ and $\beta$, defined over a finite extension $k_\Gamma$ of $k$. There is an explicitly computable constant $C_\Gamma$ such that for every number field $F \supseteq k_\Gamma$ and every $T \in \Gamma(F)$ with $\alpha(T) \ne O_1$ and $\beta(T) \ne O_2$,
\begin{equation}\label{eq:sharp}
\hgcd\bigl(\alpha(T), \beta(T)\bigr) \le \frac{2}{\delta(\Gamma)}\Bigl(\hh\bigl(\alpha(T)\bigr) + \hh\bigl(\beta(T)\bigr)\Bigr) + C_\Gamma.
\end{equation}
If $T \in \Gamma(F)$ has infinite order for a number field $F \supseteq k_\Gamma$, then
\[
\lim_{n \to \infty} \frac{\hgcd\bigl(\alpha(nT), \beta(nT)\bigr)}{\hh(\alpha(nT)) + \hh(\beta(nT))} = \frac{2}{\delta(\Gamma)}.
\]
\end{theorem}

\begin{theorem}\label{thm:threshold}
Let $E_1, E_2$ be elliptic curves over $k$ given by \eqref{eq:weier}, and let $\varepsilon > 0$ be rational. Only finitely many isogeny curves $\Gamma$ have $\delta(\Gamma) < 2/\varepsilon$, and there are explicitly computable constants $B^* \in \N$ and $C^* > 0$, depending only on $E_1, E_2, k$ and $\varepsilon$, such that \eqref{eq:main} holds for every number field $F \supseteq k$ and every pair with $P_1 \ne O_1$ and $P_2 \ne O_2$ that lies on none of them. On each of them, \eqref{eq:main} fails along the multiples of any point of infinite order. In particular, \eqref{eq:main} holds for all pairs with $P_1 \ne O_1$ and $P_2 \ne O_2$ if and only if $\varepsilon \ge \varepsilon_0(E_1, E_2)$, and $\varepsilon_0(E_1, E_2)$ is computable.
\end{theorem}

So the union of the isogeny curves with $\delta(\Gamma) < 2/\varepsilon$ is the smallest Zariski-closed set outside which \eqref{eq:main} holds for all $F \supseteq k$: no translates and no other curves occur, and each of these curves is exceptional over a finite extension of its field of definition. Over a fixed field $F$, only the listed curves with $\Gamma(F)$ infinite are exceptional. Theorem~\ref{thm:main} is the case where there are no isogeny curves. For the graph of an isogeny $\phi$, Theorem~\ref{thm:sharp} gives the limit $2/(1+\deg\phi)$ along $(nP, \phi(nP))$ (Figure~\ref{fig:sharp}); since points of infinite order exist over a finite extension, \eqref{eq:main} then fails for $\varepsilon < 2/(1+\deg\phi)$ already in bounded degree. Theorem~\ref{thm:sharp} is close to folklore for graphs and for the subgroups $\{(aT, bT)\}$ of $E \times E$ (Remark~\ref{rem:folklore}). Its role here is to give Theorem~\ref{thm:threshold} the exact value $2/\delta(\Gamma)$ on every isogeny curve, including curves that are not graphs, on which $\delta(\Gamma)$ can be smaller than on every graph of the same pair (see the example below).

For $E \times E$ with $E$ without complex multiplication, the isogeny curves are the subgroups $\{(aT, bT)\}$ with $\gcd(a, b) = 1$ and $ab \ne 0$, and $\delta = a^2 + b^2$; so $\varepsilon_0(E, E) = 1$, attained on the diagonal, and the trivial bound cannot be improved. Assuming Vojta's conjecture, Silverman showed over $\Q$ (with no additive constant) that the exceptional set lies in finitely many translates of the subgroups $\{(aT, bT)\}$ with $a^2 + b^2 \le 2/\varepsilon$ (including the axes $(1,0)$ and $(0,1)$, whose translates are the fibres)~\cite[Thm.~3]{Sil05}. For~\eqref{eq:main}, Theorem~\ref{thm:threshold} shows that among non-axis subgroups his list is exact except for its boundary case (over any field where $E$ has positive rank), and that neither the translates nor the fibres are exceptional (Remark~\ref{rem:folklore}).

The optimal constant need not be attained on a graph: whenever $\alpha : E' \to E_1$ and $\beta : E' \to E_2$ are $2$-isogenies with different kernels and $E_1$ has no complex multiplication (so that every isogeny $E_1 \to E_2$ has degree $4n^2$, since the cyclic $\beta \circ \hat\alpha$ generates $\Hom_{\bar k}(E_1, E_2)$), the image of $(\alpha, \beta)$ has $\delta = 4$, while the graph of the cyclic $4$-isogeny $\beta \circ \hat\alpha$ has $\delta = 5$; so $\varepsilon_0(E_1, E_2) = 1/2$, not $2/5$. Non-isogeny over the base field is not enough for Theorem~\ref{thm:main}, as the following example shows.

\begin{example}\label{ex:37a}
Let $E_1 : y^2 = x^3 - 16x + 16$, a model of the curve \texttt{37.a1}, and let $E_2 : y^2 = x^3 - 400x + 2000$ be its quadratic twist by $5$. These curves are not isogenous over $\Q$, but $\phi(x,y) = (5x, 5\sqrt5\,y)$ is an isomorphism $\phi : E_1 \to E_2$ over $\Q(\sqrt5)$. For $P = (0,4) \in E_1(\Q)$, which has infinite order, Theorem~\ref{thm:sharp}, applied to the graph of $\phi$, gives $\hgcd(nP, \phi(nP)) / (\hh(nP) + \hh(\phi(nP))) \to 1$ over the quadratic field $\Q(\sqrt5)$ (Section~\ref{sec:sharp}).
\end{example}

\subsection{Elliptic divisibility sequences}\label{sec:eds}
Over $\Q$, applied to the multiples of two points, Theorems~\ref{thm:main}, \ref{thm:sharp} and~\ref{thm:threshold} give the following.

\begin{corollary}\label{cor:eds}
Let $E_1, E_2$ be elliptic curves over $\Q$ given by \eqref{eq:weier}, and let $P_i \in E_i(\Q)$ be points of infinite order. Write $x_i(nP_i) = A_{n,i}/D_{n,i}^2$ in lowest terms with $D_{n,i} \ge 1$.
\begin{enumerate}[label=(\alph*)]
\item If the multiples of $(P_1, P_2)$ are Zariski dense in $E_1 \times E_2$ (for instance, if $E_1$ and $E_2$ are not isogenous over $\Q$), then for every rational $\varepsilon > 0$ there is an explicitly computable constant $C$ such that
\[
\log \gcd(D_{n,1}, D_{n,2}) \le \varepsilon n^2 + C \qquad\text{for all } n \ge 1.
\]
\item Otherwise the identity component $\Gamma$ of the Zariski closure of the multiples of $(P_1, P_2)$ is an isogeny curve, and
\[
\limsup_{n \to \infty} \frac{\log\gcd(D_{n,1}, D_{n,2})}{n^2} = \frac{\hh(P_1) + \hh(P_2)}{\delta(\Gamma)} > 0.
\]
\end{enumerate}
\end{corollary}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=0.60cm, y=3.7cm, font=\scriptsize]
  \fill[green!10] (0,0) rectangle (10.8,0.4);
  \draw[black!70, -{Latex[length=1.6mm]}] (0,0) -- (12.6,0);
  \node[below] at (5.5,-0.13) {$\delta(\Gamma) = \deg\alpha + \deg\beta$};
  \draw[black!70, -{Latex[length=1.6mm]}] (0,0) -- (0,1.16);
  \node[anchor=south west, inner sep=1pt] at (-0.1,1.17) {limiting ratio $\hgcd/(\hh(P_1)+\hh(P_2))$};
  \draw[black!60] (-0.12,0) -- (0.12,0); \node[left] at (-0.12,0) {$0$};
  \draw[black!60] (-0.12,0.4) -- (0.12,0.4); \node[left, yshift=-1.5pt] at (-0.12,0.4) {$2/5$};
  \draw[black!60] (-0.12,0.5) -- (0.12,0.5); \node[left, yshift=1.5pt] at (-0.12,0.5) {$1/2$};
  \draw[black!60] (-0.12,1) -- (0.12,1); \node[left] at (-0.12,1) {$1$};
  \foreach \dd in {1,...,10} {
    \draw[black!60] (\dd,-0.024) -- (\dd,0.024);
    \pgfmathtruncatemacro{\del}{\dd+1}
    \node[below] at (\dd,-0.024) {$\del$};
  }
  \draw[black!60] (11.05,-0.038) -- (11.25,0.038);
  \draw[black!60] (11.25,-0.038) -- (11.45,0.038);
  \node[below, align=center] at (12,-0.024) {not\\[-1pt]isogenous\\[-1pt]over $\bar\Q$};
  \draw[black!70, line width=0.6pt] (0,0.4) -- (10.8,0.4);
  \node[right, black!80] at (10.8,0.4) {$\varepsilon = 2/5$};
  \draw[black!55, dashed, line width=0.7pt, domain=1:10.6, samples=60] plot (\x, {2/(1+\x)});
  \foreach \dd in {1,2} {
    \fill[red!75!black] (\dd,{2/(1+\dd)}) circle [radius=2.7pt];
  }
  \foreach \dd in {4,...,10} {
    \draw[green!45!black, line width=0.95pt, fill=white] (\dd,{2/(1+\dd)}) circle [radius=2.6pt];
  }
  \fill[white] (3,0.5) circle [radius=5.2pt];
  \fill[red!75!black] (3,0.5) circle [radius=2.7pt];
  \draw[red!75!black, line width=0.85pt] (3,0.5) circle [radius=5.2pt];
  \draw[red!75!black, line width=0.45pt] (3,0.425) -- (3,0.25);
  \node[anchor=north, red!75!black] at (3,0.25) {also non-graph ($\delta{=}4$)};
  \fill[green!45!black] (11.86,-0.022) rectangle (12.14,0.022);
  \draw[black!55, dashed, line width=0.7pt] (4.7,1.06) -- (5.3,1.06);
  \node[right] at (5.4,1.06) {Theorem~\ref{thm:sharp}: exact limit $2/\delta(\Gamma)$ on every isogeny curve};
  \fill[red!75!black] (5.0,0.94) circle [radius=2.7pt];
  \node[right, red!75!black] at (5.4,0.94) {above $\varepsilon$: exceptional ($\delta < 2/\varepsilon$, Theorem~\ref{thm:threshold})};
  \fill[red!75!black] (5.0,0.82) circle [radius=2.7pt];
  \draw[red!75!black, line width=0.85pt] (5.0,0.82) circle [radius=5.2pt];
  \node[right, red!75!black] at (5.4,0.82) {also attained by a non-graph curve ($\delta = 4$, graphs $\delta \ge 5$)};
  \draw[green!45!black, line width=0.95pt, fill=white] (5.0,0.70) circle [radius=2.6pt];
  \node[right, green!35!black] at (5.4,0.70) {on or below $\varepsilon$: non-exceptional (Theorem~\ref{thm:threshold})};
  \fill[green!45!black] (4.86,0.558) rectangle (5.14,0.602);
  \node[right, green!35!black] at (5.4,0.58) {not isogenous over $\bar\Q$: $0$ over fixed $F$ (Theorem~\ref{thm:main})};
\end{tikzpicture}
\caption{The limiting ratio $2/\delta(\Gamma)$ along an isogeny curve $\Gamma$ (Theorem~\ref{thm:sharp}), shown at the same threshold $\varepsilon = 2/5$ as Figure~\ref{fig:before-after}. Curves strictly above the line ($\delta < 5$, filled red circles and ringed dot) form the exact exceptional set (Theorem~\ref{thm:threshold}); those on or below it ($\delta \ge 5$, open green circles, including the boundary $\delta = 5$) satisfy \eqref{eq:main}. Circles mark values attainable by isogeny graphs ($\delta = 1 + \deg\phi$, Remark~\ref{rem:folklore}); the ring around $\delta = 4$ highlights that this value (also attained by $3$-isogeny graphs) is achieved by a non-graph curve for a pair whose graphs all have $\delta \ge 5$ (giving $\varepsilon_0 = 1/2$, not $2/5$); the green square marks the limit $0$ over any fixed number field $F$ for curves not isogenous over $\bar\Q$ (Theorem~\ref{thm:main}).}
\label{fig:sharp}
\end{figure}

The sequences $(D_{n,i})_{n \ge 1}$ are elliptic divisibility sequences, and Corollary~\ref{cor:eds} says that $\log\gcd(D_{n,1}, D_{n,2})/n^2 \to 0$, effectively, exactly when the multiples of $(P_1, P_2)$ are Zariski dense: this is the elliptic analogue of the Bugeaud--Corvaja--Zannier bound highlighted in Problem~225*~\cite{Sil20}, in Silverman's setting of a Zariski-dense cyclic subgroup of $E_1 \times E_2$, isogenous curves included. Assuming Vojta's conjecture, Silverman proved $\log D_{nP} \le \varepsilon n^2 + C$ for the abelian divisibility sequence of a point $P$ whose multiples are Zariski dense in an abelian variety over $\Q$ of dimension at least two~\cite[Prop.~9(b)]{Sil05}; there $D_{nP}$ is defined with the N\'eron model, and for $E_1 \times E_2$ it agrees with $\gcd(D_{n,1}, D_{n,2})$ up to a factor bounded independently of $n$, since the N\'eron model of $E_1 \times E_2$ is the product of those of $E_1$ and $E_2$, which agree with the models \eqref{eq:weier} outside finitely many primes. The Ailon--Rudnick question of Problem~225* remains open (Question~\ref{q:AR}). For curves not isogenous over $\bar\Q$, Theorem~\ref{thm:main} also gives the two-index form $\log\gcd(D_{m,1}, D_{n,2}) \le \varepsilon(m^2 + n^2) + C$ for all $m, n \ge 1$, the analogue of Silverman's Example~2 in~\cite{Sil05}.

Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} compare these results with earlier ones.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
 & Before & After (this paper) \\
\midrule
$E_1, E_2$ not isogenous over $\bar\Q$ & Assuming Vojta's conjecture, for abelian varieties over $\Q$ ($\dim \ge 2$): $\hgcd \le \varepsilon h + C$ off translates of abelian subvarieties (for $E_1 \times E_2$: fibres); $C$ ineffective~\cite[Prop.~9]{Sil05}. Vojta's conjecture~\cite{Voj98} predicts bounded-degree bounds with a discriminant term and no explicit constants. & Effective bound \eqref{eq:main} from~\cite{Alp26}, with additive term explicit in $[F:\Q]$ and $\dF(F)$, across all number fields and degrees, with no exceptional set (Theorem~\ref{thm:main}). \\
\addlinespace
Two elliptic divisibility sequences & $\log\gcd \le \varepsilon n^2 + C$ assuming Vojta's conjecture~\cite[Prop.~9(b)]{Sil05}; highlighted as not known in the EMS Newsletter's \emph{Solved and Unsolved Problems} column (Problem~225*~\cite{Sil20}). Without Vojta's conjecture, only $O(n^2)$ over number fields (function-field analogues~\cite{BCT24, GHT18, Sil04}). & Effective bound $\log\gcd \le \varepsilon n^2 + C$ for every pair with Zariski-dense multiples, isogenous curves included, from~\cite{Alp26}; otherwise an explicit positive $\limsup$ (Corollary~\ref{cor:eds}). \\
\addlinespace
Isogenous pairs & For $E \times E$ (non-CM), over $\Q$ (no additive constant), assuming Vojta's conjecture: exceptional set contained in finitely many translates of $\{(aT, bT)\}$ with $a^2+b^2 \le 2/\varepsilon$ (our normalization, including the axes)~\cite[Thm.~3]{Sil05}. & Any $E_1, E_2$, every degree: exact limit $2/\delta(\Gamma)$ on every isogeny curve $\Gamma$ (Theorem~\ref{thm:sharp}, elementary; folklore on graphs and $E \times E$); with~\cite{Alp26}, exact exceptional set $\{\Gamma : \delta(\Gamma) < 2/\varepsilon\}$, no translates (Theorem~\ref{thm:threshold}). \\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{What was known and what is proved here (using~\cite{Alp26} for the upper bounds).}
\label{tab:before-after}
\end{table}

\subsection{The input and the method}
The explicit Vojta inequality of~\cite{Alp26}, recalled in Section~\ref{sec:vojta}, bounds heights outside an explicitly described proper Zariski-closed set, for points of every degree, with constants that are explicit (if very large) functions of the presentation of the variety.

We apply it to the blowup $X$ of $E_1 \times E_2$ at $(O_1, O_2)$, whose canonical divisor is the exceptional curve $E_X$. This gives \eqref{eq:main} outside an explicit proper closed subset $Z \subset X$. The work is to remove $Z$ in every degree. The components of $Z$ are points, which contribute a constant; curves of genus one, which by the non-isogeny hypothesis are horizontal or vertical fibres, on which the gcd height is bounded outright; and curves of genus at least two, on which a second application of the explicit Vojta inequality, now on the curve, bounds the height of all points of every degree. Apart from $E_X$, which carries no pair with $P_1 \ne O_1$ and $P_2 \ne O_2$, rational curves do not occur. Over a fixed field, Faltings' theorem~\cite{Fal83} leaves only finitely many points on the curves of genus at least two, though not effectively; in higher degree such curves can carry infinitely many points, which is why the second application is needed. For isogenous curves the genus-one components may also be translates of isogeny curves that miss the origin, on which the gcd height is bounded, or isogeny curves themselves; on the latter, an elementary comparison at each finite place shows that the gcd height is the finite part of the height of a Weierstrass coordinate, which identifies the exceptional set exactly. Throughout, the comparison between the gcd height and Silverman's blowup height is exact at the finite places (Lemma~\ref{lem:weil}).

\subsection{Organization}
Section~\ref{sec:heights} fixes normalizations and states the explicit Vojta inequality. Section~\ref{sec:blowup} studies the blowup and the gcd height. Section~\ref{sec:proof} proves Theorem~\ref{thm:main}, Section~\ref{sec:sharp} proves Theorems~\ref{thm:sharp} and~\ref{thm:threshold} and Corollary~\ref{cor:eds}, and Section~\ref{sec:discussion} discusses the discriminant term, higher-dimensional analogues and open questions. Appendix~\ref{app:formal} matches our notation to~\cite{Alp26} and proves Lemma~\ref{lem:present}, and Appendix~\ref{app:charts} constructs the explicit charts and moduli on the blowup.

\section{Heights and the explicit Vojta inequality}\label{sec:heights}

\subsection{Places and heights}
Let $F$ be a number field with set of places $M_F = M_F^\infty \sqcup M_F^0$. For $w \in M_F^\infty$ coming from an embedding $\iota : F \hookrightarrow \mathbb{C}$, put $|x|_w := |\iota(x)|$ and $\nw{x} := |x|_w^{d_w}$, where $d_w = 1$ if $w$ is real and $d_w = 2$ if $w$ is complex. For $w \in M_F^0$ with prime $\mathfrak{p}_w$, put $\nw{x} := N\mathfrak{p}_w^{-\ord_{\mathfrak p_w}(x)}$ and $\log N(w) := \log N\mathfrak{p}_w$; set $\log N(w) := 0$ for $w \in M_F^\infty$. Then $\prod_{w} \nw{x} = 1$ for $x \in F^\times$. The absolute logarithmic height of $(x_0 : \dots : x_n) \in \PP^n(F)$ is
\[
h(x_0 : \dots : x_n) = \frac{1}{[F:\Q]} \sum_{w \in M_F} \log \max_j \nw{x_j},
\]
and $h(x) := h(1 : x)$ for $x \in F$.

For a positive integer $N$ and $w \in M_F$, put $\bw(N) := \max(\nw{N}, \nw{N}^{-1})$. Thus $\bw(N) = N^{d_w}$ at archimedean places and $\bw(N) = N\mathfrak{p}_w^{\ord_{\mathfrak p_w}(N)}$ at finite places. If $N_1 \mid N_2$ then $\bw(N_1) \le \bw(N_2)$ at every place, $\bw(N_1N_2) = \bw(N_1)\bw(N_2)$, and
\begin{equation}\label{eq:sumbeta}
\sum_{w \in M_F} \log \bw(N) = [F:\Q]\log N + \log N_{F/\Q}(N) = 2[F:\Q]\log N.
\end{equation}
The explicit Vojta inequality measures local error terms by these integers $\bw(N)$.

\subsection{Presentations and Weil functions with explicit modulus}\label{sec:presentation}
Let $V$ be a smooth projective geometrically integral variety of dimension $d$ over $k$, with function field $k(V)$. Let $K$ be a canonical divisor, $D$ a reduced divisor with normal crossings, and $A$ a big divisor on $V$. The explicit Vojta inequality needs these data in a concrete form, a presentation: affine charts, local equations of $K$, $D$ and $A$, a top form and sections of $mA$. Its constants depend on the presentation only through one integer, its size, and on the local heights only through an integer modulus.

\begin{definition}\label{def:presentation}
A \emph{presentation} $\Delta$ of $(V; K, D, A)$ consists of:
\begin{enumerate}[label=(\roman*)]
\item an affine open cover $V = U_0 \cup \dots \cup U_q$ by nonempty opens and, for each $i$, nonzero functions $t_i = (t_{i,1}, \dots, t_{i,s})$ that generate $\OO(U_i)$ as a $k$-algebra;
\item a transcendence basis $\tau = (\tau_1, \dots, \tau_d)$ of $k(V)/k$ taken among the $t_{0,j}$, where the $t_{0,j}$ generate $k(V)$ as a field over $\Q$ (for instance, $t_0$ contains a primitive element of $k$);
\item a function $\varphi \in k(V)^\times$ with $K = \operatorname{div}(\varphi\, d\tau_1 \wedge \dots \wedge d\tau_d)$;
\item local equations $\kappa_i, h_i, \ell_i$ of $K$, $D$, $A$ on $U_i$;
\item an integer $m \ge 1$ and functions $\sigma_0 \ne 0, \sigma_1, \dots, \sigma_d$ with $\operatorname{div}(\sigma_j) + mA \ge 0$ and $\sigma_1/\sigma_0, \dots, \sigma_d/\sigma_0$ algebraically independent over $k$.
\end{enumerate}
We say $\Delta$ has \emph{size} $g$ if $q + s \le g$, $m \le g$, and every function $f$ listed in (i)--(v) satisfies $H(f, \tau) = 0$ for some nonzero $H \in \Z[X, T_1, \dots, T_d]$ of total degree at most $g$ whose coefficients have absolute values summing to at most $2^g$. For $e \ge 0$, the \emph{exceptional set} $Z_\Delta(e)$ is the union of $\Supp K \cup \Supp D \cup \Supp A$, the complements $V \setminus U_i$, the support of $\operatorname{div}(\sigma_0)$, and the supports of $\operatorname{div}(H(\tau))$ for the finitely many nonzero $H \in \Z[T_1, \dots, T_d]$ of total degree at most $e$ with coefficients summing in absolute value to at most $2^e$.
\end{definition}

Each $Z_\Delta(e)$ is a proper Zariski-closed subset of $V$, and it is explicit once $\Delta$ is. It contains every curve $H(\tau) = 0$ with $H$ of degree and height at most $e$; for the tower-sized $e$ of Theorem~\ref{thm:vojta} these include many curves of genus at least two, which is why Section~\ref{sec:proof} must treat such curves.

\begin{definition}\label{def:modulus}
A \emph{local height} on $V$ is a function $\lambda$ assigning a real number $\lambda_w(P)$ to every number field $F \supseteq k$, point $P \in V(F)$ and place $w \in M_F$, which vanishes for all but finitely many $w$. Its height and truncated counting function relative to a finite set $S \subset M_k$ (where $w \nmid S$ means that $w$ lies over no place in $S$) are
\[
h_\lambda(P) := \frac{1}{[F:\Q]}\sum_{w \in M_F} \lambda_w(P), \qquad N^{(1)}_{S}(\lambda, P) := \frac{1}{[F:\Q]}\sum_{w \nmid S} \min\bigl(\lambda_w(P), \log N(w)\bigr).
\]
Let $\Xi \in \{K, D, A\}$ with local equations $e_i$ on $U_i$, and let $M, N \ge 1$ be integers. We say $\lambda$ has \emph{modulus $N$ at level $M$} for $\Xi$ if
\[
\bigl|\lambda_w(P) + \log \nw{e_i(P)}\bigr| \le \log \bw(N)
\]
whenever $P \in (U_i \setminus \Supp \Xi)(F)$ and $\nw{t_{i,j}(P)} \le \bw(M)$ for all $j$.
\end{definition}

Thus a modulus bounds the error term of $\lambda$ explicitly, by $\log\bw(N)$, on the part of each chart where the coordinates are at most $\bw(M)$; a local height with a modulus at every level is a Weil function for $\Xi$. By \eqref{eq:sumbeta}, two local heights that differ by at most $\log\bw(N)$ at every place have heights differing by at most $2\log N$.

\subsection{The explicit Vojta inequality}\label{sec:vojta}
Define $\operatorname{tw}(0, x) = x$ and $\operatorname{tw}(j+1, x) = 2^{\operatorname{tw}(j, x)}$, and put
\[
G(g) := \operatorname{tw}\bigl(5, 10^{16}(g+1)^5\bigr), \qquad \mathcal{T}(b, j) := \operatorname{tw}\bigl(3, (j+2)^{2^{2\cdot 10^{15}(b+1)^5}}\bigr).
\]

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alp26}]\label{thm:vojta}
Let $(V; K, D, A)$ be as in Section~\ref{sec:presentation}, let $\Delta$ be a presentation of size $g$, let $0 < \varepsilon \le 1$, and let $\lambda_K, \lambda_D, \lambda_A$ be local heights with a common modulus $N$ at level $G(g)!$ for $K$, $D$, $A$. Put $W := (8 + \varepsilon)\log N + 2\bigl(\log 2 + \sum_{v \in S} \log N(v)\bigr)$ for a finite set $S \subset M_k$. Let $F \supseteq k$ be a number field and $P \in V(F)$. If $B = \mathcal{T}(g, \lfloor \varepsilon^{-1}\rfloor)$ and $P \notin Z_\Delta(\max(G(g), B))$, then
\[
h_{\lambda_K}(P) + h_{\lambda_D}(P) \le N^{(1)}_S(\lambda_D, P) + \varepsilon\, h_{\lambda_A}(P) + 2^B (B + W) \bigl(\log(2[F:\Q])\bigr)^B \bigl(1 + \dF(F)\bigr).
\]
\end{theorem}

This is the case $\varepsilon \le 1$ of the explicit Vojta inequality of~\cite{Alp26}, written in the notation above; Appendix~\ref{app:formal} gives the dictionary. Theorem~\ref{thm:vojta} has the shape of Vojta's conjecture with truncated counting function~\cite{Voj98}, with explicit constants but a weaker discriminant term, whose coefficient grows with the degree $[F:\Q]$. On $\PP^1$ with $D = [0] + [1] + [\infty]$ it gives an effective form of the $abc$ conjecture for algebraic numbers of every degree, and on curves of genus at least two effective height bounds for algebraic points (compare Lemma~\ref{lem:curve}); both appear among the results stated in~\cite{Alp26}. The statement in~\cite{Alp26} also has a variant for fields of bounded degree, which we do not need. We take $D$ to be the zero divisor (so $\lambda_D = 0$ and $N^{(1)}_S = 0$) and $S = \emptyset$. Two features matter. The exceptional set is explicit, so it can be analysed; and the error term depends on $F$ only through $\log[F:\Q]$ and $\dF(F)$, which is what lets the bound cover every degree.

To apply Theorem~\ref{thm:vojta} one needs a presentation and a modulus. For the surface $X$ of Section~\ref{sec:blowup} we write both down by hand (Proposition~\ref{prop:X}). For the curves met in Section~\ref{sec:proof} we use the following general fact.

\begin{lemma}\label{lem:present}
Let $(V; K, D, A)$ be as in Section~\ref{sec:presentation}, with $V \subset \PP^n_k$, the divisors given by explicit equations, and $A$ effective. Then one can compute a presentation $\Delta$ of $(V; K, D, A)$, of some size $g$, with $\sigma_0 = 1$, together with a constant $M_0$ and local heights $\lambda_K, \lambda_D, \lambda_A$ with the following property: for every $M \ge 1$ one can compute $N(M)$ such that the three local heights have modulus $N(M)$ at level $M$. For every $F$ and $P \in V(F)$ and every $w$ there is a chart $U_i \ni P$ with $\nw{t_{i,j}(P)} \le \bw(M_0)$ for all $j$, and $\lambda_{\Xi,w}(P) = -\log\nw{e_i(P)}$ for the least such $i$ when $P \notin \Supp \Xi$, while $\lambda_{\Xi,w}(P) = 0$ when $P \in \Supp \Xi$.
\end{lemma}

\begin{proof}
See Appendix~\ref{app:formal}. In outline: cover $V$ by charts $U_i = V \cap \{\Theta_i \ne 0\}$ for forms $\Theta_i$ of positive degree, with $t_i$ the ratios $X^\alpha/\Theta_i$ of degree zero; then $t_i$ generates $\OO(U_i)$. The cover, the local equations, $\varphi$ and $\sigma$ are found by a search whose every step is a finite Gr\"obner-basis test, and the search stops because a valid choice exists. A relation $\sum_j c_j \Theta_j/X_a^{\deg \Theta_j} = 1$ on each standard affine piece gives $M_0$, and the transition units $e_i/e_j$ written as polynomials in $t_i, t_j$ give $N(M)$ by the triangle and ultrametric inequalities.
\end{proof}

\section{The blowup and the gcd height}\label{sec:blowup}

Let $E_1, E_2$ be as in \eqref{eq:weier}, let $\pi : X \to E_1 \times E_2$ be the blowup at $(O_1, O_2)$, and let $E_X = \pi^{-1}(O_1, O_2) \cong \PP^1$ be the exceptional curve. For $P_i \in E_i(F) \setminus \{O_i\}$ write $\tilde P := \pi^{-1}(P_1, P_2)$.

Let $S_9 = \{Z_1, X_1, Y_1\} \otimes \{Z_2, X_2, Y_2\}$ be the nine products of homogeneous coordinates, and $S_8 = S_9 \setminus \{Y_1Y_2\}$. The set $S_9$ spans the very ample bundle $\mathcal L = \OO(3O_1) \boxtimes \OO(3O_2)$, and $S_8$ generates $\mathcal{I}_{(O_1,O_2)} \otimes \mathcal L$ at every point: near the origin, with $\varpi_i = X_i/Y_i$ and $s_i = Z_i/Y_i$, one has $s_i = \varpi_i^3(1 - a_i\varpi_is_i - b_is_i^2)^{-1}$, and $S_8/(Y_1Y_2)$ generates $(\varpi_1, \varpi_2)$. Hence $\pi^*S_8$ generates $\pi^*\mathcal L(-E_X)$, and for $Q \in (X \setminus E_X)(F)$,
\begin{equation}\label{eq:lambdaE}
\lambda_{E,w}(Q) := \log \max_{s \in S_9} \nw{(s/\rho)(Q)} - \log \max_{s \in S_8} \nw{(s/\rho)(Q)}
\end{equation}
(for any local frame $\rho$ of $\pi^*\mathcal L$; and $\lambda_{E,w} := 0$ on $E_X$) is a Weil function for $E_X$. For $P_i \in E_i(F) \setminus \{O_i\}$, the height $h_{E_X}(\tilde P) := \frac{1}{[F:\Q]}\sum_w \lambda_{E,w}(\tilde P)$ is, up to a bounded function, Silverman's generalized gcd height of $(P_1,P_2)$ relative to $(O_1,O_2)$~\cite[\S2]{Sil05}. By Lemma~\ref{lem:weil}(1) below, $\hgcd(P_1,P_2)$ is exactly twice the finite-place part of $h_{E_X}(\tilde P)$.

\begin{lemma}\label{lem:weil}
Let $P_i \in E_i(F) \setminus \{O_i\}$. For $v \in M_k^\infty$ put $C_{i,v} := 1 + |a_i|_v + |b_i|_v$ and
\[
C_\infty := \frac{2}{[k:\Q]}\sum_{v \in M_k^\infty} d_v \log\bigl(16 (C_{1,v}C_{2,v})^{3/2}\bigr).
\]
\begin{enumerate}[label=(\arabic*)]
\item At every finite place $w$, $\lambda_{E,w}(\tilde P) = \tfrac12 \min\bigl(\log^+\nw{x_1(P_1)}, \log^+\nw{x_2(P_2)}\bigr)$.
\item At every archimedean place $w$ above $v$,
\[
0 \le \lambda_{E,w}(\tilde P) \le \tfrac12\min\bigl(\log^+\nw{x_1(P_1)}, \log^+\nw{x_2(P_2)}\bigr) + d_w\log\bigl(16(C_{1,v}C_{2,v})^{3/2}\bigr).
\]
\item Consequently $\hgcd(P_1, P_2) \le 2h_{E_X}(\tilde P) \le h(x_i(P_i)) + C_\infty$ for $i = 1, 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
On the affine part take $\rho = Z_1Z_2$. Then the numerator in \eqref{eq:lambdaE} is $\log(\Lambda_{1,w}\Lambda_{2,w})$ with $\Lambda_{i,w} = \max(1, \nw{x_i}, \nw{y_i})$, and the denominator is the maximum of $\nw{f(P_1)g(P_2)}$ over $f \in \{1, x_1, y_1\}$, $g \in \{1, x_2, y_2\}$, $(f,g) \ne (y_1, y_2)$.

(1) Let $w$ be finite and $\xi_i = \nw{x_i(P_i)}$, $\zeta_i = \nw{y_i(P_i)}$. Since $a_i, b_i$ are integral, the ultrametric inequality applied to $y_i^2 = x_i^3 + a_ix_i + b_i$ gives $\zeta_i = \xi_i^{3/2}$ if $\xi_i > 1$, and $\zeta_i \le 1$ if $\xi_i \le 1$. If $\xi_1, \xi_2 > 1$, the denominator is $\max(\zeta_1\xi_2, \xi_1\zeta_2)$ and
\[
\lambda_{E,w} = \log\frac{\zeta_1\zeta_2}{\max(\zeta_1\xi_2, \xi_1\zeta_2)} = \log\min\bigl(\xi_1^{1/2}, \xi_2^{1/2}\bigr).
\]
If $\xi_1 > 1 \ge \xi_2$, the numerator $\zeta_1$ is attained by $f = y_1, g = 1$, so $\lambda_{E,w} = 0$; the case $\xi_2 > 1 \ge \xi_1$ is symmetric, and if $\xi_1, \xi_2 \le 1$ both terms are $0$.

(2) The lower bound holds since $S_8 \subset S_9$. For the upper bound let $\xi_i = |x_i(P_i)|_w$ and $\zeta_i = |y_i(P_i)|_w$, and write $C_i = C_{i,v}$. If $\xi_i \ge 2C_i$ then $\frac12 \xi_i^{3/2} \le \zeta_i \le 2\xi_i^{3/2}$; otherwise $\max(1, \xi_i, \zeta_i) \le 4C_i^{3/2}$. Let $R$ be the ratio of the numerator to the denominator, so that $\lambda_{E,w} = d_w\log R$. If $\xi_1 \ge 2C_1$ and $\xi_2 \ge 2C_2$, compare with the term $\max(\zeta_1\xi_2, \xi_1\zeta_2)$ of the denominator: $R \le 8\min(\xi_1, \xi_2)^{1/2}$. If $\xi_1 \ge 2C_1$ and $\xi_2 < 2C_2$, compare with the term $\zeta_1$: $R \le 16C_2^{3/2}$; symmetrically $R \le 16C_1^{3/2}$ if $\xi_1 < 2C_1$ and $\xi_2 \ge 2C_2$. If $\xi_1 < 2C_1$ and $\xi_2 < 2C_2$, compare with $1$: $R \le 16(C_1C_2)^{3/2}$. In all four cases $R \le 16(C_1C_2)^{3/2}\min(\max(1,\xi_1), \max(1,\xi_2))^{1/2}$, and raising to the power $d_w$ gives (2).

(3) Sum (1) and (2) over all places; for each $v \in M_k^\infty$, $\sum_{w \mid v} d_w = [F:k]d_v$. The first inequality holds because the archimedean terms are nonnegative, and the second because $\min(\cdot, \cdot) \le \log^+\nw{x_i(P_i)}$.
\end{proof}

\begin{remark}\label{rem:gap}
The two heights in Lemma~\ref{lem:weil}(3) can differ by an unbounded amount. Take $k = \Q$ and, for large integers $n$, $P_i = (n, \sqrt{n^3 + a_in + b_i})$ over the totally real field $F = \Q(\sqrt{n^3 + a_1n + b_1}, \sqrt{n^3 + a_2n + b_2})$, of degree at most $4$. Then $x_i(P_i) = n$ is an integer, so $\hgcd(P_1,P_2) = 0$, while $\lambda_{E,w}(\tilde P) = \frac12\log n + O(1)$ at each archimedean place and $2h_{E_X}(\tilde P) = \log n + O(1)$. Theorem~\ref{thm:main} bounds the larger height $2h_{E_X}$ (Section~\ref{sec:proof}).
\end{remark}

\begin{proposition}\label{prop:X}
Let $K = E_X$, $D = 0$ and $A = \pi^*(\{O_1\} \times E_2 + E_1 \times \{O_2\})$. There is an explicit presentation $\Delta_X$ of $(X; K, D, A)$ with five charts and $\sigma = (1, x_1, x_2)$, $m = 2$, \mbox{$\tau = (x_1, x_2)$}, $\varphi = 1/(y_1y_2)$, of an explicitly computable size $g$. With $\lambda_K = \lambda_E$, $\lambda_D = 0$ and $\lambda_{A,w} = \frac12\log\max(1, \nw{x_1}) + \frac12\log\max(1,\nw{x_2})$ off $\Supp A$ (and $0$ on $\Supp A$), these local heights have the common modulus
\[
N_A(M) := 4(1+\bar a_1)^2(1+\bar a_2)^2(1+\bar b_1)^4(1+\bar b_2)^4 M^4
\]
at every level $M$, where $\bar a_i, \bar b_i$ are the least integers $\ge 1$ with $|a_i|_v \le \bar a_i$ and $|b_i|_v \le \bar b_i$ for every $v \in M_k^\infty$.
\end{proposition}

The proof, which writes down the five charts, is in Appendix~\ref{app:charts}. The hypotheses of Theorem~\ref{thm:vojta} hold for $(X; K, D, A)$: $K = E_X$ is canonical, since $K_X = \pi^*K_{E_1\times E_2} + E_X$ and $K_{E_1 \times E_2} = 0$ (explicitly, $K = \operatorname{div}(\varphi\,dx_1\wedge dx_2)$, Appendix~\ref{app:charts}); $D = 0$ has normal crossings; and $A$ is big, because the polar divisors of $x_1$ and $x_2$ on $X$ are $2\pi^*(\{O_1\} \times E_2)$ and $2\pi^*(E_1 \times \{O_2\})$, both at most $2A$, so the monomials $x_1^ax_2^b$ with $a + b \le n$ are $(n+1)(n+2)/2$ linearly independent sections of $2nA$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $\varepsilon > 0$ be rational and put $\varepsilon' := \min(\varepsilon/2, 1/2)$. We bound $2h_{E_X}(\tilde P)$, which suffices by Lemma~\ref{lem:weil}(3).

\subsection{Step 1: the surface}
Apply Theorem~\ref{thm:vojta} to $X$, with the presentation $\Delta_X$ and the local heights of Proposition~\ref{prop:X}, modulus $N := N_A(G(g)!)$, $S = \emptyset$ and $\varepsilon'$. Put $B := \mathcal{T}(g, \lfloor 1/\varepsilon'\rfloor)$ and $Z := Z_{\Delta_X}(\max(G(g), B))$. For $\tilde P \notin Z$,
\[
h_{E_X}(\tilde P) \le \varepsilon' h_{\lambda_A}(\tilde P) + 2^B(B+W)\bigl(\log(2[F:\Q])\bigr)^B\bigl(1 + \dF(F)\bigr).
\]
Here $h_{\lambda_A}(\tilde P) = \frac12 h(x_1(P_1)) + \frac12h(x_2(P_2)) \le \hh(P_1) + \hh(P_2) + c(E_1) + c(E_2)$, where $c(E_i)$ is the explicit constant of Silverman~\cite[Thm.~1.1]{Sil90} bounding $\frac12 h(x(P)) - \hh(P)$ on $E_i$. Multiplying by $2$ gives \eqref{eq:main} for $\tilde P \notin Z$.

\subsection{Step 2: the exceptional set}
The set $Z$ is an explicit proper closed subset of $X$. By primary decomposition over $k$ we compute a finite extension $k'/k$ and the geometrically irreducible components of $Z$ over $k'$: finitely many points and curves. Let $\tilde P = \pi^{-1}(P_1,P_2) \in Z$ with $P_i \ne O_i$, and let $C$ be a component containing it.

\emph{(a) $C \subset E_X \cup \Supp A$.} Impossible, since $P_1 \ne O_1$ and $P_2 \ne O_2$.

\emph{(b) $C$ is a point $Q$.} Then $(P_1,P_2) = \pi(Q)$ is a fixed pair, and $2h_{E_X}(Q) \le h(x_1(P_1)) + C_\infty$ is a constant.

For a curve $C \not\subset E_X$, let $C' = \pi(C) \subset E_1 \times E_2$ and let $\nu : \tilde C \to C'$ be the normalization (effectively computable via~\cite{GP08}), of genus $g_C$.

\emph{(c) $g_C = 0$.} Impossible: an abelian surface contains no rational curves.

\emph{(d) $g_C = 1$.} We first classify the genus-one curves.

\begin{lemma}\label{lem:genus1}
If $\Hom_{\bar k}(E_1, E_2) = 0$, every irreducible curve of geometric genus one in $(E_1 \times E_2)_{\bar k}$ is a fibre $\{Q_1\} \times E_2$ or $E_1 \times \{Q_2\}$.
\end{lemma}

\begin{proof}
The map from the normalization, an elliptic curve, to $E_1 \times E_2$ is a translate of a homomorphism~\cite[\S4]{Mum70}, so the curve is a translate of an elliptic subgroup $E' \subset E_1 \times E_2$. If both projections of $E'$ were nonzero they would be isogenies, and the dual of the first followed by the second would be a nonzero isogeny $E_1 \to E' \to E_2$. So one projection is zero.
\end{proof}

If $C' = \{Q_1\} \times E_2$ with $Q_1 \ne O_1$, Lemma~\ref{lem:weil}(3) with $i = 1$ gives $2h_{E_X}(\tilde P) \le h(x_1(Q_1)) + C_\infty$, a constant independent of $F$ and $P_2$; the other fibres are symmetric, and fibres through $O_i$ contain no relevant points.

\emph{(e) $g_C \ge 2$.} The finitely many singular points of $C'$ contribute constants as in (b). For the others we use the following lemma.

\begin{lemma}\label{lem:curve}
Let $\tilde C$ be a smooth projective curve of genus at least $2$ over a number field $k'$, given by explicit equations, and let $f \in k'(\tilde C)$ be nonconstant. There are explicitly computable $B_C \in \N$, $c_1, c_2 > 0$ and a finite set $\Sigma \subset \tilde C(\bar k)$ such that for every number field $F' \supseteq k'$ and every $Q \in \tilde C(F') \setminus \Sigma$,
\[
h(f(Q)) \le c_1 \bigl(\log(2[F':\Q])\bigr)^{B_C}\bigl(1 + \dF(F')\bigr) + c_2.
\]
\end{lemma}

\begin{proof}
Let $\omega$ be a nonzero regular differential and $K_{\tilde C} = \operatorname{div}(\omega)$, a canonical divisor which is effective of degree $2g_C - 2 \ge 2$; it is big, since $\dim H^0(\tilde C, mK_{\tilde C}) = (2m-1)(g_C-1)$ for $m \ge 2$. By Lemma~\ref{lem:present} with $D = 0$ and $A = K_{\tilde C}$ we obtain a presentation of some size $g'$ and a local height $\lambda$ for $K_{\tilde C}$ with modulus $N := N(G(g')!)$ at level $G(g')!$. Theorem~\ref{thm:vojta} with $\lambda_K = \lambda_A = \lambda$, $\lambda_D = 0$, $S = \emptyset$, $\varepsilon = 1/2$ and $B_C := \mathcal{T}(g', 2)$ gives $h_\lambda(Q) \le \frac12 h_\lambda(Q) + \mathrm{err}(F')$, that is $h_\lambda(Q) \le 2\,\mathrm{err}(F')$, for $Q \notin Z_{\tilde C} := Z_\Delta(\max(G(g'), B_C))$, a finite set since $\tilde C$ is a curve; here $\mathrm{err}(F') = 2^{B_C}(B_C + W)(\log(2[F':\Q]))^{B_C}(1 + \dF(F'))$, with $W$ as in Theorem~\ref{thm:vojta} for this modulus, $\varepsilon = 1/2$ and $S = \emptyset$.

It remains to compare $h(f(Q))$ with $h_\lambda(Q)$. Let $(f)_\infty$ be the polar divisor of $f$, of degree $d_f \ge 1$, and let $m_C := \lceil (d_f + 2g_C)/(2g_C - 2)\rceil$. Then $\deg(m_CK_{\tilde C} - (f)_\infty) \ge 2g_C$, so $|m_CK_{\tilde C} - (f)_\infty|$ is base-point free; let $(s_j)_j$ be a basis. Each $s_j$ and $fs_j$ is a section of $m_CK_{\tilde C}$ (since $\operatorname{div}(f) \ge -(f)_\infty$ and $\operatorname{div}(s_j) \ge (f)_\infty - m_CK_{\tilde C}$), hence a polynomial in the chart coordinates times $\kappa_i^{-m_C}$. Bounding these polynomials on the chart part where the coordinates are at most $\bw(M_0)$ gives an integer $N_1$ with $\nw{u(Q)} \le \nw{\kappa_i(Q)}^{-m_C}\bw(N_1)$ for $u \in \{s_j, fs_j\}$, where $U_i$ is the least chart of Lemma~\ref{lem:present} for $(Q, w)$, so that $\lambda_w(Q) = -\log\nw{\kappa_i(Q)}$. Choose $j_0$ with $s_{j_0}(Q) \ne 0$ (for $Q \notin \Supp K_{\tilde C} \cup \Supp (f)_\infty$ the value $s_{j_0}(Q)$ is finite). By the product formula and \eqref{eq:sumbeta},
\[
h(f(Q)) = \frac{1}{[F':\Q]}\sum_w \log\max\bigl(\nw{s_{j_0}(Q)}, \nw{f(Q)s_{j_0}(Q)}\bigr) \le m_C h_\lambda(Q) + 2\log N_1.
\]
Take $\Sigma = Z_{\tilde C} \cup \Supp K_{\tilde C} \cup \Supp (f)_\infty$.
\end{proof}

Lemma~\ref{lem:curve}, a consequence of Theorem~\ref{thm:vojta}, is an effective Mordell theorem in every degree. As noted after Theorem~\ref{thm:vojta}, a bound of this kind is also among the statements of~\cite{Alp26} (for plane models, with $\log|D_F|$ in place of $\dF(F)$); we derive it from Theorem~\ref{thm:vojta} so that the paper uses a single input and the error term keeps the form $(\log(2[F:\Q]))^{B}(1 + \dF(F))$.

Apply Lemma~\ref{lem:curve} to $\tilde C$ over $k'$ with $f = x_1\circ\nu$, which is nonconstant since otherwise $C'$ would be a fibre of genus one. For $(P_1,P_2) \in C'$ smooth with $P_i \in E_i(F)$, the lift $Q$ lies in $\tilde C(F')$ with $F' = Fk'$. The finitely many points of $\Sigma$ give constants, and otherwise
\[
2h_{E_X}(\tilde P) \le h(x_1(P_1)) + C_\infty \le c_1\bigl(\log(2[F':\Q])\bigr)^{B_C}\bigl(1+\dF(F')\bigr) + c_2 + C_\infty.
\]

\subsection{Step 3: changing the field}
We return from $F' = Fk'$ to $F$. Since $[F':F] \le [k':k]$,
\[
\log(2[F':\Q]) \le \Bigl(1 + \frac{\log[k':k]}{\log 2}\Bigr)\log(2[F:\Q]).
\]
For the discriminant, let $\mathfrak P$ be a prime of $F'$ above primes $\mathfrak p$ of $F$, $\mathfrak q$ of $k'$ and $p$ of $\Q$. The ring of integers of the completion $k'_{\mathfrak q}$ is monogenic over $\Z_p$, say $\Z_p[\gamma]$~\cite[Ch.~III, \S6]{Ser79}. If $f_\gamma$ and $g_\gamma$ are the minimal polynomials of $\gamma$ over the completion $F_{\mathfrak p}$ and over $\Q_p$, then $f_\gamma \mid g_\gamma$, so the local different of $F'_{\mathfrak P}/F_{\mathfrak p}$ divides $f_\gamma'(\gamma)$ (as $F'_{\mathfrak P} = F_{\mathfrak p}(\gamma)$), which divides $g_\gamma'(\gamma)$, which generates the different of $k'_{\mathfrak q}/\Q_p$. By the tower law for differents, the different of $F'/\Q$ divides the product of the differents of $F/\Q$ and $k'/\Q$ extended to $F'$, so $|D_{F'}|$ divides $|D_F|^{[F':F]}|D_{k'}|^{[F':k']}$, and
\[
\dF(F') \le \dF(F) + \dF(k') \le \bigl(1 + \dF(k')\bigr)\bigl(1 + \dF(F)\bigr).
\]

\subsection{Step 4: the constants}
Let $B^*$ be the maximum of $B$ and the finitely many $B_C$. Since $\log(2[F:\Q]) \ge \log 2$, each term $(\log(2[F:\Q]))^b$ with $b \le B^*$ is at most $(\log 2)^{-B^*}(\log(2[F:\Q]))^{B^*}$. Collecting the bound of Step~1 and the constants of Step~2 into one constant $C^*$ proves \eqref{eq:main} for every pair. If $[F:k] \le r$ then $\log(2[F:\Q]) \le \log(2r[k:\Q])$, which gives the bounded-degree form. This proves Theorem~\ref{thm:main}. \qed

\section{Isogeny curves}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Fix a short Weierstrass model $y^2 = x^3 + a_\Gamma x + b_\Gamma$ of $\Gamma$ over $k_\Gamma$, with $a_\Gamma, b_\Gamma$ integral, origin $(O_1, O_2)$ and coordinate $x_\Gamma$. Since $(\alpha, \beta)$ is the inclusion of $\Gamma$, $\ker\alpha \cap \ker\beta = \{O\}$.

\emph{Rational functions.} Since $\alpha$ commutes with $[-1]$, $x_1 \circ \alpha = p_\alpha(x_\Gamma)/q_\alpha(x_\Gamma)$ with coprime $p_\alpha, q_\alpha \in k_\Gamma[t]$; the function has a double pole at $O$ and at each point of $\ker\alpha$, so $\deg p_\alpha = \deg\alpha$, $\deg q_\alpha = \deg\alpha - 1$, and the roots of $q_\alpha$ are the $x_\Gamma(R)$ with $R \in \ker\alpha \setminus \{O\}$. Likewise $x_2 \circ \beta = p_\beta(x_\Gamma)/q_\beta(x_\Gamma)$. The polynomials $q_\alpha$ and $q_\beta$ are coprime: a common root $x_\Gamma(R) = x_\Gamma(R')$ with $R \in \ker\alpha$, $R' \in \ker\beta$ gives $R' = \pm R \in \ker\alpha \cap \ker\beta$. So there are explicit $\theta_\alpha, \theta_\beta \in k_\Gamma[t]$ with $\theta_\alpha q_\alpha + \theta_\beta q_\beta = 1$.

\emph{Local comparison.} Let $S_\Gamma$ be the finite set of finite places $v$ of $k_\Gamma$ at which a coefficient of $p_\alpha, q_\alpha, p_\beta, q_\beta, \theta_\alpha, \theta_\beta$ is not integral, or a leading coefficient of $p_\alpha, q_\alpha, p_\beta, q_\beta$ is not a unit. Let $w$ be a finite place of $F$ above $v$, let $|\cdot|$ be the absolute value on $F_w$ extending the $p$-adic absolute value of $\Q_p$ ($|p| = 1/p$), and put $\xi = x_\Gamma(T)$ and $\mu_w(T) := \min(\log^+|x_1(\alpha(T))|, \log^+|x_2(\beta(T))|)$. If $v \notin S_\Gamma$, then $\mu_w(T) = \log^+|\xi|$: for $|\xi| > 1$ the leading terms dominate, so $|x_1(\alpha(T))| = |x_2(\beta(T))| = |\xi|$; for $|\xi| \le 1$, $1 = |\theta_\alpha(\xi)q_\alpha(\xi) + \theta_\beta(\xi)q_\beta(\xi)| \le \max(|q_\alpha(\xi)|, |q_\beta(\xi)|)$ forces $|q_\alpha(\xi)| = 1$ or $|q_\beta(\xi)| = 1$, and then $|x_1(\alpha(T))| \le 1$ or $|x_2(\beta(T))| \le 1$. If $v \in S_\Gamma$, let $R_v \ge \max(1, |\mathrm{lc}(q_\alpha)/\mathrm{lc}(p_\alpha)|, |\mathrm{lc}(q_\beta)/\mathrm{lc}(p_\beta)|)$ be such that the leading term of each of $p_\alpha, q_\alpha, p_\beta, q_\beta$ strictly dominates at every $|\xi| > R_v$. For $|\xi| > R_v$, $\mu_w(T) - \log|\xi|$ is the smaller of $\log|\mathrm{lc}(p_\alpha)/\mathrm{lc}(q_\alpha)|$ and $\log|\mathrm{lc}(p_\beta)/\mathrm{lc}(q_\beta)|$; for $|\xi| \le R_v$, one has $0 \le \log^+|\xi| \le \log R_v$, and the identity $\theta_\alpha q_\alpha + \theta_\beta q_\beta = 1$ bounds $\max(|q_\alpha(\xi)|, |q_\beta(\xi)|)$ below, so $\mu_w(T)$ is bounded above. In both cases $|\mu_w(T) - \log^+|\xi|| \le c_v$ for an explicit $c_v$ that depends only on $v$, not on $F$, $w$ or $T$.

\emph{Summing.} With $\nw{\cdot} = |\cdot|^{n_w}$, $n_w = [F_w : \Q_p]$, $n_v := [k_{\Gamma,v} : \Q_p]$ and $\sum_{w \mid v} n_w = [F:k_\Gamma]\,n_v$, the definition \eqref{eq:hgcd} gives
\begin{equation}\label{eq:hfin}
\Bigl|\hgcd\bigl(\alpha(T), \beta(T)\bigr) - h_{\mathrm{fin}}(x_\Gamma(T))\Bigr| \le \frac{1}{[k_\Gamma:\Q]}\sum_{v \in S_\Gamma} n_v c_v, \quad h_{\mathrm{fin}}(x) := \frac{1}{[F:\Q]}\sum_{w \in M_F^0}\log^+\nw{x},
\end{equation}
a bound independent of $F$.

\emph{Upper bound.} Since the archimedean terms $\log^+\nw{x}$ are nonnegative, $h_{\mathrm{fin}}(x_\Gamma(T)) \le h(x_\Gamma(T)) \le 2\hh_\Gamma(T) + 2c(\Gamma)$, with $c(\Gamma)$ Silverman's explicit constant for $\Gamma$ as in Step~1 of Section~\ref{sec:proof}~\cite[Thm.~1.1]{Sil90}, uniformly over all algebraic points. As $\hh(\alpha(T)) = \deg\alpha\,\hh_\Gamma(T)$ and $\hh(\beta(T)) = \deg\beta\,\hh_\Gamma(T)$, this gives \eqref{eq:sharp}.

\emph{Limit.} Let $T$ have infinite order; then $nT \notin \ker\alpha \cup \ker\beta$ for all $n \ge 1$. By \eqref{eq:hfin}, $\hgcd(\alpha(nT), \beta(nT)) = h(x_\Gamma(nT)) - h_\infty(nT) + O(1)$, where $h_\infty$ is the archimedean part of $h(x_\Gamma)$. By Siegel's theorem, in the form given in~\cite[Ch.~IX, \S3]{Sil09}, $h_\infty(nT) = o(n^2)$, while $h(x_\Gamma(nT)) = 2n^2\hh_\Gamma(T) + O(1)$ with $\hh_\Gamma(T) > 0$. Dividing by $\hh(\alpha(nT)) + \hh(\beta(nT)) = \delta(\Gamma) n^2 \hh_\Gamma(T)$ gives the limit $2/\delta(\Gamma)$.
\end{proof}

For the graph of $\phi$, $\alpha = \mathrm{id}$ and $q_\alpha = 1$, and the proof reduces to a comparison of $x_1$ with $x_2 \circ \phi$.

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
\emph{Finiteness.} An isogeny curve with $\delta(\Gamma) < 2/\varepsilon$ has both projections of degree less than $2/\varepsilon$; there are finitely many such, and they can be listed with V\'elu's formulas (no bound from~\cite{MW90} is needed here).

\emph{Failure on the listed curves.} Let $\Gamma$ be an isogeny curve with $\delta(\Gamma) < 2/\varepsilon$, and $T$ a point of infinite order on it over a finite extension of $k_\Gamma$ (for instance a point with $x_\Gamma \in k_\Gamma$ of height larger than $2c(\Gamma)$, over a quadratic extension, has $\hh_\Gamma > 0$). By the limit in Theorem~\ref{thm:sharp}, which is $2/\delta(\Gamma) > \varepsilon$, the pairs $(\alpha(nT), \beta(nT))$, all defined over one number field, violate \eqref{eq:main}. (In particular, every such $\Gamma$ is forced into the exceptional set $Z$ of Step~1 below.) Applied to a curve with $2/\delta(\Gamma) = \varepsilon_0(E_1, E_2)$, this gives the ``only if''.

\emph{The bound off the listed curves.} We follow Section~\ref{sec:proof}, bounding $\hgcd \le 2h_{E_X}$ (Lemma~\ref{lem:weil}(3)). Step~1 does not use the non-isogeny hypothesis, nor do parts (a), (b), (c) and (e) of Step~2, Step~3 and Step~4. In part (d), the proof of Lemma~\ref{lem:genus1} shows without that hypothesis that $C'$ is a translate $\Gamma_0 + P^0$ of an elliptic subgroup $\Gamma_0$, and there are three cases. (Here $C'$, $\Gamma_0$ and $P^0$ are defined over a finite extension $k'$ of $k$; as in Step~3 we work over $Fk'$, which changes neither $\hgcd$ nor $\hh$, and the constants stay uniform in $F$.)
\begin{enumerate}[label=(\roman*)]
\item $\Gamma_0$ is $\{O_1\} \times E_2$ or $E_1 \times \{O_2\}$: then $C'$ is a fibre, treated as in Section~\ref{sec:proof}.
\item $(O_1, O_2) \notin C'$: with $\alpha, \beta$ the projections of $\Gamma_0$ and $C' = \Gamma_0 + P^0$, $P^0 = (P^0_1, P^0_2)$, the points of $C'$ are $(\alpha(T) + P^0_1, \beta(T) + P^0_2)$ with $T \in \Gamma_0$, and the functions $f_1 = x_1(\alpha(T) + P^0_1)$ and $f_2 = x_2(\beta(T) + P^0_2)$ on $\Gamma_0$ have no common pole. Let $\mathcal U_0 = \{Z_0 \ne 0\}$ and $\mathcal U_1 = \{Y_0 \ne 0\}$ be the affine charts of a Weierstrass model $[X_0 : Y_0 : Z_0]$ of $\Gamma_0$ with integral coefficients ($\mathcal U_1$ contains the origin, a pole of $f_1$ if $P^0_1 = O_1$). The polar divisors of $f_1$ and $f_2$ are disjoint, so on each $\mathcal U_j$ the ideals of their polar divisors are comaximal, and a Gr\"obner-basis computation as in Appendix~\ref{app:formal}~\cite{GTZ88, GP08} gives regular functions $\theta_{1,j}, \theta_{2,j}$ on $\mathcal U_j$ with $\theta_{1,j} + \theta_{2,j} = 1$ and $\theta_{1,j}f_1$, $\theta_{2,j}f_2$ regular on $\mathcal U_j$. At a place where all these functions have integral coefficients, every point of $\Gamma_0(F_w)$ lies in a chart with integral coordinates; there one of $|\theta_{1,j}|, |\theta_{2,j}|$ equals $1$, so $|f_1| \le 1$ or $|f_2| \le 1$, and the minimum in \eqref{eq:hgcd} is $0$. At the finitely many other places the same identity, as in the step $|\xi| \le R_v$ above, bounds it by $n_wc'_v$. Summing as in \eqref{eq:hfin}, $\hgcd$ is bounded on $C'$ by a constant independent of $F$.
\item $(O_1, O_2) \in C'$: then $P^0 \in \Gamma_0$, so $C' = \Gamma_0$ is an isogeny curve. If $\delta(\Gamma_0) < 2/\varepsilon$ it is one of the listed curves, whose points are excluded. Otherwise $2/\delta(\Gamma_0) \le \varepsilon$, and \eqref{eq:sharp} gives $\hgcd(P_1, P_2) \le \frac{2}{\delta(\Gamma_0)}(\hh(P_1) + \hh(P_2)) + C_{\Gamma_0} \le \varepsilon(\hh(P_1) + \hh(P_2)) + C_{\Gamma_0}$.
\end{enumerate}
Case (iii) uses only $2/\delta(\Gamma_0) \le \varepsilon$. If $\varepsilon \ge \varepsilon_0(E_1, E_2)$ no curve is listed, which gives the ``if'', with the threshold $\varepsilon = \varepsilon_0(E_1, E_2)$ included. In Theorem~\ref{thm:threshold} the bound is proved for $\hgcd$, not for the larger height $2h_{E_X}$ (cases~(ii) and~(iii) treat finite places only).

\emph{Computing $\varepsilon_0(E_1, E_2)$.} Every homomorphism $E_1 \to E_2$ over $\bar k$ is defined over $L = k(E_1[3], E_2[3])$~\cite{Sil92}, and over $L$ Masser and W\"ustholz bound the least degree $d_0$ of an isogeny effectively~\cite{MW90}; listing the isogenies from $E_1$ of degree up to that bound (V\'elu's formulas) decides whether $\Hom_{\bar k}(E_1, E_2) \ne 0$ and finds an isogeny of degree $d_0$. Its graph has $\delta = 1 + d_0$. An isogeny curve with $\delta(\Gamma) \le 1 + d_0$ has both projections of degree at most $d_0$, so it is the image of a pair of isogenies $E' \to E_1$, $E' \to E_2$ of degree at most $d_0$ from one of finitely many curves $E'$, all of which can be listed. The largest $2/\delta$ among them is $\varepsilon_0(E_1, E_2)$.
\end{proof}

\begin{remark}\label{rem:folklore}
Two cases of Theorem~\ref{thm:sharp} are folklore. For the graph of an isogeny $\phi$ the upper bound is the trivial bound $\hgcd(P, \phi(P)) \le h(x_1(P)) + O(1)$, and the limit follows from Siegel's theorem, since $\phi$ maps the kernel of reduction into the kernel of reduction at every prime of good reduction; for $\phi = [m]$ on $E \times E$ this is $D_n \mid D_{mn}$, where $x(nP) = A_n/D_n^2$ in lowest terms. For a subgroup $\{(aT, bT)\}$ of $E \times E$ with $\gcd(a, b) = 1$ and $ab \ne 0$ (and $D_n$ now defined by $T$), strong divisibility gives $\gcd(D_{an}, D_{bn}) = D_n$, since at each prime one of $a, b$ is a unit and multiplication by it preserves the valuation on the kernel of reduction; Siegel's theorem then gives the limit $2/(a^2+b^2)$. Theorem~\ref{thm:sharp} extends this to every isogeny curve, such as the curve of Section~\ref{sec:main} with $\deg\alpha = \deg\beta = 2$, with the identity $\theta_\alpha q_\alpha + \theta_\beta q_\beta = 1$ of its proof in place of $\gcd(a, b) = 1$, and with a constant uniform in the degree.

Silverman's Theorem~3 in~\cite{Sil05} uses another normalization: writing $x(P) = A_P/D_P^2$ in lowest terms and $H(P) = \max(|A_P|, D_P^2)$, his constant $\varepsilon_{\mathrm{Sil}}$ bounds $\gcd(D_P, D_Q)$ by $(H(P)H(Q))^{\varepsilon_{\mathrm{Sil}}}$, and Silverman's subgroups are those with $a^2 + b^2 \le 1/(2\varepsilon_{\mathrm{Sil}})$. Since $\varepsilon = 4\varepsilon_{\mathrm{Sil}}$ in the normalization of \eqref{eq:main}, the condition reads $a^2 + b^2 \le 2/\varepsilon$. By Theorem~\ref{thm:threshold}, for \eqref{eq:main} each non-axis subgroup ($ab \ne 0$) is exceptional exactly when $a^2 + b^2 < 2/\varepsilon$ (over any field where $E$ has a point of infinite order), so the boundary case $a^2 + b^2 = 2/\varepsilon$, the fibres, and all translates are not exceptional for \eqref{eq:main}.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:eds}]
Over $\Q$, since $x_i(nP_i) = A_{n,i}/D_{n,i}^2$ in lowest terms, $\log^+\|x_i(nP_i)\|_p = 2\ord_p(D_{n,i})\log p$, so $\hgcd(nP_1, nP_2) = 2\log\gcd(D_{n,1}, D_{n,2})$; and $\hh(nP_i) = n^2\hh(P_i)$.

(a) If $(nP_1, nP_2)$ lay on an isogeny curve $\Gamma$ for some $n \ge 1$, every multiple of $(P_1, P_2)$ would lie in the finite union of the translates $j(P_1, P_2) + \Gamma$, $0 \le j < n$, a proper closed subset. So no $(nP_1, nP_2)$ lies on an isogeny curve, and $nP_i \ne O_i$. Theorem~\ref{thm:threshold} with $k = F = \Q$ and a rational $\varepsilon' > 0$ with $\varepsilon'(\hh(P_1) + \hh(P_2)) \le 2\varepsilon$, chosen using an explicit upper bound for $\hh(P_i)$, gives the claim. (For curves not isogenous over $\bar\Q$, Theorem~\ref{thm:main} suffices.)

(b) The closure of the multiples is a proper algebraic subgroup of dimension one, so its identity component $\Gamma$ is an elliptic curve through the origin, defined over $\Q$, and it is not an axis since $P_1, P_2$ have infinite order. Let $N_0$ be the index of $\Gamma$ in the closure; the closure is the union of the translates $j(P_1, P_2) + \Gamma$, $0 \le j < N_0$, so $(nP_1, nP_2) \in \Gamma$ exactly when $N_0 \mid n$. For $n = mN_0$, $(nP_1, nP_2) = mT$ with $T = (N_0P_1, N_0P_2) \in \Gamma(\Q)$ of infinite order, and the limit in Theorem~\ref{thm:sharp} gives $\log\gcd(D_{n,1}, D_{n,2})/n^2 \to (\hh(P_1) + \hh(P_2))/\delta(\Gamma)$. For $N_0 \nmid n$, $(nP_1, nP_2)$ lies on a translate of $\Gamma$ that misses the origin, on which $\hgcd$ is bounded by case~(ii) of the proof of Theorem~\ref{thm:threshold}. Hence the $\limsup$ is as stated.
\end{proof}

\begin{proof}[Details for Example~\ref{ex:37a}]
The substitution $x = 4x'$, $y = 4(2y'+1)$ takes $y'^2 + y' = x'^3 - x'$, the curve \texttt{37.a1}, to $E_1$. Here $4a^3 + 27b^2 = -2^8\cdot 37$ and $j(E_1) = 110592/37$ is not an integer, so $E_1$ has no complex multiplication. The map $(x,y) \mapsto (5x, 5\sqrt5\,y)$ is an isomorphism $\phi : E_1 \to E_2$ over $\Q(\sqrt5)$, and the nontrivial automorphism of $\Q(\sqrt5)$ sends $\phi$ to $-\phi$. Since $\Hom_{\bar\Q}(E_1,E_2) = \Z\phi$, no nonzero homomorphism is defined over $\Q$. The point $P = (0,4)$ has $2P = (4,4)$ and $4P = (8,-20)$; by the Nagell--Lutz theorem a torsion point $(x,y)$ with $y \ne 0$ satisfies $y^2 \mid 4a^3 + 27b^2$, and $400 \nmid 2^8\cdot 37$, so $4P$, hence $P$, has infinite order. Theorem~\ref{thm:sharp} with $\deg\phi = 1$ gives the limit $1$.
\end{proof}

\section{Discussion}\label{sec:discussion}
\emph{The additive term and the constants.} In Theorem~\ref{thm:main} (where $E_1, E_2$ are not isogenous over $\bar k$), for $\varepsilon < 1$ the term in $\dF(F)$ cannot be dropped: for a prime $p$, the points $P_i$ with $x_i(P_i) = 1/p$ are defined over a field $F$ of degree at most $4$ over $k$, and $\hgcd(P_1, P_2)/(\hh(P_1) + \hh(P_2)) \to 1$ as $p \to \infty$, so in bounded degree the additive term must grow with the discriminant. Since $\dF(F) = O(\log p)$ for these fields (here $F = k(\sqrt{u_1}, \sqrt{u_2})$ with $u_i = p + a_ip^3 + b_ip^4 \in \OO_k$, and the relative discriminant of $k(\sqrt{u_i})/k$ divides $4u_i$), it must grow at least linearly in $\dF(F)$, so the first power of $\dF(F)$ in \eqref{eq:main} cannot be lowered. For $\varepsilon \ge 1$ no such term is needed, since $\hgcd(P_1, P_2) \le \hh(P_1) + \hh(P_2) + O(1)$ with $O(1)$ independent of $F$. The constants $B^*$ and $C^*$ are explicit but enormous: they inherit the towers of exponentials in the functions $G$ and $\mathcal{T}$ of Theorem~\ref{thm:vojta}. Any improvement in the explicit Vojta inequality on surfaces and curves passes directly to Theorem~\ref{thm:main}, since the rest of the argument loses only explicit factors. The polylogarithmic factor $(\log(2[F:\Q]))^{B^*}$ in \eqref{eq:main} enters only through Theorem~\ref{thm:vojta}; neither the bounded-degree conjecture of~\cite{Voj98} nor the family $x_i = 1/p$ above exhibits any growth in $[F:\Q]$ beyond $\dF(F)$. We therefore expect it to be removable with a constant uniform across all degrees (stronger than the bounded-degree form of~\cite{Voj98}).

\begin{conjecture}\label{conj:linear}
In Theorems~\ref{thm:main} and~\ref{thm:threshold}, the degree factor $(\log(2[F:\Q]))^{B^*}$ can be removed: for every $\varepsilon > 0$ there is a constant $C = C(E_1, E_2, k, \varepsilon) > 0$, independent of $F$, such that
\[
\hgcd(P_1, P_2) \;\le\; \varepsilon\bigl(\hh(P_1) + \hh(P_2)\bigr) + C\bigl(1 + \dF(F)\bigr)
\]
for every number field $F \supseteq k$ and every pair $(P_1, P_2) \in (E_1(F) \setminus \{O_1\}) \times (E_2(F) \setminus \{O_2\})$ not lying on any isogeny curve $\Gamma$ with $\delta(\Gamma) < 2/\varepsilon$.
\end{conjecture}

Outside a Zariski-closed exceptional set, Vojta's conjecture for algebraic points~\cite{Voj98} predicts the universal coefficient $1$ on $\dF(F)$ for $h_{E_X}$, hence $2$ for $\hgcd$. Because removing the exceptional set replaces the surface bound by curve bounds whose constants depend on the geometry of the components of $Z$, we leave the coefficient $C$ in Conjecture~\ref{conj:linear} dependent on $E_1, E_2, k$ and $\varepsilon$.

\emph{Isogenous curves and higher dimension.} For isogenous curves the optimal constant $\varepsilon_0(E_1, E_2)$ is a finite computation in the isogeny class. It is $1$ for $E \times E$, so there the trivial bound is sharp; in general it need not be attained on a graph (Section~\ref{sec:main}). Since $\delta(\Gamma) = \Gamma \cdot (\{O_1\} \times E_2 + E_1 \times \{O_2\})$, the gain over the trivial bound is governed by the least intersection number of an isogeny curve with the two axes: $\varepsilon_0(E_1, E_2) = 2/\min_\Gamma \Gamma \cdot (\{O_1\} \times E_2 + E_1 \times \{O_2\})$. Because translates missing the origin have bounded gcd height and blowups of higher-dimensional abelian varieties at the origin still have effective canonical divisor, we expect the same translate-free elliptic-curve classification to hold for products of arbitrarily many elliptic curves (and, more generally, for a polarized abelian variety $(A, L)$ with $\Gamma \cdot L$ bounded in terms of $1/\varepsilon$).

\begin{conjecture}\label{conj:higher}
Let $E_1, \dots, E_m$ ($m \ge 3$) be elliptic curves over $k$ given by \eqref{eq:weier}, and for $P_i \in E_i(F) \setminus \{O_i\}$ put
\[
\hgcd(P_1, \dots, P_m) := \frac{1}{[F:\Q]} \sum_{w \in M_F^0} \min_{1 \le i \le m} \log^+\nw{x_i(P_i)}.
\]
Then for every $\varepsilon > 0$ and every $r \ge 1$ there is a constant $C_r = C_r(E_1, \dots, E_m, k, \varepsilon) > 0$ such that
\[
\hgcd(P_1, \dots, P_m) \;\le\; \varepsilon\sum_{i=1}^m \hh(P_i) + C_r\bigl(1 + \dF(F)\bigr)
\]
for all $F \supseteq k$ with $[F:k] \le r$ and all $(P_1, \dots, P_m) \in \prod_{i=1}^m (E_i(F) \setminus \{O_i\})$ not lying on any of the finitely many elliptic curves $\Gamma \subset (E_1 \times \dots \times E_m)_{\bar k}$ through $(O_1, \dots, O_m)$ with all projections $\alpha_i := \pi_i|_\Gamma$ nonzero and $\delta(\Gamma) := \sum_{i=1}^m \deg\alpha_i < 2/\varepsilon$. In particular, neither translates nor higher-dimensional abelian subvarieties belong to the exceptional set, and the bound holds for all $r \ge 1$ with no exceptional set if and only if $\varepsilon \ge \max_\Gamma 2/\delta(\Gamma)$ (with the maximum set to $0$ if no such $\Gamma$ exists).
\end{conjecture}

\emph{The Ailon--Rudnick question.} Problem~225* in the \emph{EMS Newsletter}~\cite{Sil20} also asks for the elliptic analogue of the Ailon--Rudnick question; see also~\cite[Conj.~10]{Sil05}. Our methods give upper bounds only and say nothing about it.

\begin{question}[Silverman~\cite{Sil20}]\label{q:AR}
Let $E_1, E_2$ be elliptic curves over $\Q$ given by \eqref{eq:weier}, and let $P_i \in E_i(\Q)$ be points such that the multiples of $(P_1, P_2)$ are Zariski dense in $E_1 \times E_2$, with $D_{n,i}$ as in Corollary~\ref{cor:eds}. Is $\gcd(D_{n,1}, D_{n,2}) = \gcd(D_{1,1}, D_{1,2})$ for infinitely many $n \ge 1$?
\end{question}

\clearpage
\appendix
\section{The formal statement of the explicit Vojta inequality}\label{app:formal}
Theorem~\ref{thm:vojta} is the proposition \texttt{vojtaExplicit} $=$ \texttt{VojtaExplicitWith fiveExponentials threeFold} in the file \texttt{VojtaConjecture.lean} of~\cite{Alp26}, one of the two conjuncts of the proposition \texttt{Statement} of that file. The table lists the correspondence.

\begin{center}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.52\textwidth}p{0.42\textwidth}@{}}
\toprule
\texttt{VojtaConjecture.lean} & this paper \\
\midrule
\texttt{Variety k}, \texttt{V.Point F} & $V$ as in Section~\ref{sec:presentation}, $V(F)$ \\
\texttt{Place F}, \texttt{w.norm}, \texttt{w.logNorm} & $M_F$, $\nw{\cdot}$, $\log N(w)$ \\
\texttt{w.bound N} & $\bw(N)$ \\
\texttt{logRoot F} & $\dF(F)$ \\
\texttt{tower}, \texttt{fiveExponentials}, \texttt{threeFold} & $\operatorname{tw}$, $G$, $\mathcal{T}$ \\
\texttt{K.IsCanonical}, \texttt{D.IsNormalCrossings}, \texttt{A.IsBig} & the standing hypotheses of Section~\ref{sec:presentation} \\
\texttt{Data K D A g} & presentation of size $g$ (Definition~\ref{def:presentation}) \\
\texttt{Atlas} (\texttt{U}, \texttt{t}, \texttt{base}, \texttt{covers}, \texttt{coordinates}, \texttt{ne\_zero}, \texttt{generates}, \texttt{independent}), \texttt{Data.nonempty} & Definition~\ref{def:presentation}(i), (ii) \\
\texttt{Divisor.IsBigBy m $\sigma$} & Definition~\ref{def:presentation}(v) \\
\texttt{AlgOfSize g $\tau$ f}, \texttt{Bounded} & the size condition in Definition~\ref{def:presentation} \\
\texttt{Data.exceptional e} & $Z_\Delta(e)$ \\
\texttt{HasModulus atlas E f l M N} & $\lambda = $ the local height \texttt{l} has modulus $N$ at level $M$ for $\Xi$ \\
\texttt{Data.IsModulus e $\varepsilon$ lK lD lA N} & common modulus $N$ at level $e!$, plus a clause void for $\varepsilon \le 1$ \\
\texttt{l.height P / finrank $\Q$ k} & $h_\lambda(P)$ \\
\texttt{l.truncatedCount P S / finrank $\Q$ k} & $N^{(1)}_S(\lambda, P)$ \\
\texttt{w.LiesOver v} & $w \mid v$ \\
\texttt{weilTerm S $\varepsilon$ N} & $W$ \\
\bottomrule
\end{tabular}
\end{center}

Four remarks on the translation. First, \texttt{LocalHeight.height} divides by $[F:k]$ and \texttt{Inequality} divides again by $[k:\Q]$, which gives our normalization by $[F:\Q]$. Second, the inequality clauses of \texttt{VojtaExplicitWith} hold for every presentation and every $N$ satisfying \texttt{IsModulus}, whose clauses \texttt{HasModulus} are two-sided bounds exactly as in Definition~\ref{def:modulus}. Third, \texttt{IsModulus} has a fourth clause, a lower bound for $h_{\lambda_A}$, guarded by the hypothesis $1 < \varepsilon$; since we always take $\varepsilon \le 1$, it is void. Fourth, \texttt{height} in~\cite{Alp26} is a finite-support sum, which is $0$ when the support is infinite; Definition~\ref{def:modulus} requires finite support, so $h_\lambda$ agrees with \texttt{height}.

\begin{proof}[Proof of Lemma~\ref{lem:present}]
Let $V \subset \PP^n_k$ have homogeneous prime ideal $I$. For a form $\Theta_0$ of positive degree not in $I$, the chart $U = V \cap \{\Theta_0 \ne 0\}$ is affine with coordinate ring $(k[X]/I)_{(\Theta_0)}$, which is generated by the nonzero ratios $X^\alpha/\Theta_0$ with $|\alpha| = \deg \Theta_0$; taking these (with a nonzero integral primitive element of $k$, padded with $1$ so all charts have a common coordinate count $s$) as the coordinates $t$ makes condition (i) of Definition~\ref{def:presentation} automatic.

\emph{The presentation.} Enumerate tuples of forms $\Theta_0, \dots, \Theta_q$ and candidate rational functions $\kappa_i, h_i, \ell_i, \varphi, \sigma_j$ by degree and coefficient size. Each condition of Definition~\ref{def:presentation} is decided in finite time by ideal membership, saturation, elimination or primary decomposition~\cite{GTZ88, GP08}: the cover by a relation $X_a^r \equiv \sum_j C_{j,a}\Theta_j \pmod I$ for each $a$; a local equation by comparing divisors on the chart; the canonical form by writing $\varphi\,d\tau_1\wedge\dots\wedge d\tau_d$ in a local basis of $\Omega^d$ on a cover of each chart by Jacobian minors and testing that the coefficient, divided by $\kappa_i$, is a unit; the sections by testing $\sigma_j \ell_i^m \in \OO(U_i)$; algebraic independence by an elimination ideal; and the integer relations $H(f,\tau) = 0$ by elimination followed by a norm from $k(\tau)$ to $\Q(\tau)$. A valid choice exists, so the search stops. When $A$ is effective, $1$ is a section of every $mA$, and the algebra $\bigcup_m H^0(V, mA)$ has transcendence degree $d$ because $A$ is big; so we may take $\sigma_0 = 1$.

\emph{The chart rule.} Given $P$ and $w$, pick $a$ with $\nw{X_a(P)}$ maximal. Dividing the cover relation by $X_a^r$ gives $\sum_j c_{j,a}(\Theta_j/X_a^{\deg \Theta_j}) = 1$ with coefficients polynomial in the ratios $X_b/X_a$, all of norm at most $1$. So some $\Theta_j/X_a^{\deg \Theta_j}$ is bounded below at $w$, by $\bw(d_c)^{-1}$ at finite places and by $((q+1)L_cH_c)^{-d_w}$ at archimedean ones, where $d_c$, $L_c$, $H_c$ bound the denominators, number of terms and archimedean sizes of the coefficients. Every coordinate of $U_j$ (including the primitive element of $k$) is then at most $\bw(M_0)$ for an explicit $M_0$.

\emph{The modulus.} On $U_i \cap U_j$ the ratio $e_i/e_j$ of local equations of $\Xi$ is a unit, and it and its inverse are explicit polynomials $\Phi_{ij}$, $\Psi_{ij}$ in $t_i, t_j$. If the coordinates of $P$ on $U_i$ are at most $\bw(M)$ and those on $U_j$ at most $\bw(M_0)$, the triangle and ultrametric inequalities bound $\nw{\Phi_{ij}(P)}$ and $\nw{\Psi_{ij}(P)}$ by $\bw(N_{ij}(M))$, where $N_{ij}(M)$ is the product of $d_\Phi L_\Phi \lceil H_\Phi\rceil (MM_0)^{\deg\Phi}$ over $\Phi \in \{\Phi_{ij}, \Psi_{ij}\}$; here $d_\Phi$ is a common denominator of the coefficients of $\Phi$, $L_\Phi$ its number of monomials, $H_\Phi$ the largest archimedean absolute value of a coefficient, and $\deg\Phi$ its total degree. Since $\lambda_{\Xi,w}(P) + \log\nw{e_i(P)} = \log\nw{(e_i/e_j)(P)}$ for the least admissible $j$, the product $N(M)$ of the $N_{ij}(M)$ over all pairs $(i, j)$ and over $\Xi \in \{K, D, A\}$ is a common modulus at level $M$ for the three local heights. Finally, for fixed $P \notin \Supp \Xi$, each $e_i(P)$ with $P \in U_i$ lies in $F^\times$, so $\nw{e_i(P)} = 1$ for all but finitely many $w$; since there are finitely many charts, $\lambda_{\Xi,w}(P) = 0$ for all but finitely many $w$, and $\lambda_\Xi$ is a local height.
\end{proof}

\section{Explicit charts on the blowup}\label{app:charts}

This appendix proves Proposition~\ref{prop:X}. Throughout, $E_i$ is given by \eqref{eq:weier} in homogeneous coordinates $[X_i : Y_i : Z_i]$, with $O_i = [0:1:0]$, $\varpi_i = X_i/Y_i$ and $s_i = Z_i/Y_i$.

\subsection{The embedding}
Index the eight sections in $S_8$ as
\[
Z_1Z_2,\ X_1Z_2,\ Y_1Z_2,\ Z_1X_2,\ X_1X_2,\ Y_1X_2,\ Z_1Y_2,\ X_1Y_2,
\]
and let $W_{ZZ}, W_{XZ}, \dots, W_{XY}$ be the corresponding coordinates on $\PP^7$. Since $S_8$ generates $\mathcal I_{(O_1,O_2)}\otimes\mathcal L$, the blowup $X$ is the closure of the graph of $(P_1,P_2) \mapsto [s(P_1,P_2)]_{s \in S_8}$ in $\PP^2 \times \PP^2 \times \PP^7$~\cite[II.7.13]{Har77}, embedded in $\PP^{71}$ by the Segre map. Its ideal is obtained from the two Weierstrass equations, the Segre relations and the minors $s\,W_{s'} - s'\,W_s$, saturated with respect to $S_8$. On $E_X$ all $W_s$ vanish except $W_{XY}$ and $W_{YX}$, and $[W_{XY} : W_{YX}] = [\varpi_1 : \varpi_2]$.

\subsection{Five charts}
Put $H_i := Y_i(Y_i^2 - b_iZ_i^2)$. On $E_i$ the equation reads $Z_i(Y_i^2 - b_iZ_i^2) = X_i(X_i^2 + a_iZ_i^2)$, which gives two facts, valid for all $a_i, b_i$:
\begin{enumerate}[label=(F\arabic*)]
\item $E_i = \{Z_i \ne 0\} \cup \{H_i \ne 0\}$, because $Z_i = 0$ only at $O_i$, where $H_i = 1$;
\item on $\{H_i \ne 0\}$ the function $\varpi_i$ has divisor exactly $O_i$: if $X_i = 0$ then $Z_i(Y_i^2 - b_iZ_i^2) = 0$, which forces $Z_i = 0$.
\end{enumerate}
Define five forms of degree $3$ in the Segre coordinates,
\[
\Theta_0 = Z_1^3Z_2^3W_{ZZ}^3,\quad \Theta_1 = Z_1^3H_2W_{ZY}^3,\quad \Theta_2 = H_1Z_2^3W_{YZ}^3,\quad \Theta_3 = H_1H_2W_{XY}^3,\quad \Theta_4 = H_1H_2W_{YX}^3,
\]
and let $U_j = X \cap \{\Theta_j \ne 0\}$, with coordinates $t_j$ the nonzero degree-zero ratios $\mathbf{Z}^\alpha/\Theta_j$, where $\mathbf{Z}^\alpha$ runs over the monomials of degree $3$ in the Segre coordinates, together with a nonzero integral primitive element of $k$.

\begin{proof}[Proof of Proposition~\ref{prop:X}, the presentation]
\emph{Cover.} Let $Q \in X$ lie over $(P_1, P_2)$. If $P_1 \ne O_1$ and $P_2 \ne O_2$ then $Q \in U_0$. If $P_1 \ne O_1 = P_2$, then $Z_1 \ne 0$, $H_2(O_2) = 1$ and $W_{ZY}(Q) \ne 0$, so $Q \in U_1$; symmetrically $Q \in U_2$ if $P_1 = O_1 \ne P_2$. If $Q \in E_X$, then $H_1 = H_2 = 1$ and one of $W_{XY}, W_{YX}$ is nonzero, so $Q \in U_3 \cup U_4$.

\emph{Local equations.} With $D = 0$ take $h_j = 1$. The charts $U_0, U_1, U_2$ miss $E_X$, so $\kappa_0 = \kappa_1 = \kappa_2 = 1$. On $U_3$ one has $\varpi_2 = \varpi_1 W_{YX}/W_{XY}$, and $W_{XY} \ne 0$ excludes the strict transform of $O_1 \times E_2$; by (F2), $\operatorname{div}(\varpi_1) = E_X$ on $U_3$, so $\kappa_3 = \varpi_1$, and symmetrically $\kappa_4 = \varpi_2$. For $A$, (F2) gives $\ell = (1, \varpi_2, \varpi_1, \varpi_1\varpi_2, \varpi_1\varpi_2)$.

\emph{Canonical form.} The differentials $\omega_i = dx_i/(2y_i)$ have no zeros or poles on $E_i$, and $\varphi\,dx_1\wedge dx_2 = 4\pi^*(\omega_1\wedge\omega_2)$ with $\varphi = 1/(y_1y_2)$. Near $O_i$, $\omega_i$ is a unit times $d\varpi_i$; on $U_3$, writing $\varpi_2 = \varpi_1v$, $\pi^*(\omega_1\wedge\omega_2)$ is a unit times $\varpi_1\,d\varpi_1\wedge dv$, whose divisor is $E_X$. Hence $\operatorname{div}(\varphi\,dx_1\wedge dx_2) = E_X$.

\emph{Sections.} Take $m = 2$ and $\sigma = (1, x_1, x_2)$. On $U_1$, $x_2\varpi_2^2 = X_2^3/(Y_2^2Z_2) = 1 - a_2\varpi_2s_2 - b_2s_2^2$ is regular, and similarly on the other charts, so $\operatorname{div}(\sigma_j) + 2A \ge 0$.

\emph{Size.} Every listed function is algebraic over $\Q(x_1, x_2)$; taking norms from $k(x_1,x_2)$ to $\Q(x_1,x_2)$ and clearing denominators gives the integer relations, whose degrees and coefficient sums give $g$.
\end{proof}

\subsection{The moduli}
Only the explicitness of the constants below matters; we do not optimize them.
Let $\bar a_i, \bar b_i$ be as in Proposition~\ref{prop:X}, and fix a chart $U_j$, a place $w$ and a point $Q \in U_j(F)$ whose coordinates satisfy $\nw{t_{j,l}(Q)} \le \bw(M)$.

\emph{The modulus for $\lambda_E$.} Use the frames $\rho = Z_1Z_2, Z_1Y_2, Y_1Z_2, Y_1Y_2, Y_1Y_2$ on $U_0, \dots, U_4$. On each chart both $S_9/\rho$ and $S_8/(\kappa_j\rho)$ contain the constant $1$, so both maxima in \eqref{eq:lambdaE} are at least $1$. Every element of these sets is a combination of at most four coordinates in $t_j$ with coefficients among $1, -b_1, -b_2, b_1b_2$; for instance on $U_3$, $f_1f_2/(Y_1Y_2) = f_1(Y_1^2 - b_1Z_1^2)f_2(Y_2^2 - b_2Z_2^2)W_{XY}^3/\Theta_3$ with $f_i \in \{Z_i, X_i, Y_i\}$, and $s/(X_1Y_2) = W_s/W_{XY} = H_1H_2W_sW_{XY}^2/\Theta_3$ for $s \in S_8$. The ultrametric and triangle inequalities bound both maxima by $\bw(N_K(M))$ with $N_K(M) = (1+\bar b_1)(1+\bar b_2)M$, so $|\lambda_{E,w}(Q) + \log\nw{\kappa_j(Q)}| \le \log\bw(N_K(M))$.

\emph{The modulus for $\lambda_A$.} It suffices to treat each factor $\lambda_{O_i,w} = \frac12\log\max(1, \nw{x_i})$. Over $\{Z_i \ne 0\}$ the local equation is $1$ and $x_i$ is a coordinate combination, so $0 \le \lambda_{O_i,w} \le \frac12\log\bw((1+\bar b_{3-i})M)$ (and $\frac12\log\bw(M)$ at finite places, since $b_{3-i} \in \OO_k$). Over $\{H_i \ne 0\}$ the local equation is $\varpi_i$; with $u_i := \varpi_i^2x_i = 1 - a_i\varpi_is_i - b_is_i^2$,
\[
\lambda_{O_i,w} + \log\nw{\varpi_i} = \tfrac12\log\max\bigl(\nw{\varpi_i^2}, \nw{u_i}\bigr).
\]
The function $\eta_i = Y_i^3/H_i = (1 - b_is_i^2)^{-1}$ is regular there, and squaring $1 - b_is_i^2 - u_i = a_i\varpi_is_i$ gives the identity
\begin{equation}\label{eq:unit}
1 = \mu_1u_i + \mu_2\varpi_i^2, \qquad \mu_1 = \eta_i^2(1 + a_i\varpi_is_i - b_is_i^2), \quad \mu_2 = \eta_i^2a_i^2s_i^2.
\end{equation}
On $U_3$ and $U_4$ the functions $\varpi_i$, $s_i$ and $\eta_i$ are combinations of at most four, four and two coordinates, so $|\varpi_i|_w, |s_i|_w \le (1+\bar b_i)(1+\bar b_{3-i})M$ and $|\eta_i|_w \le (1+\bar b_{3-i})M$ (smaller on $U_1, U_2$), and $|\mu_1|_w + |\mu_2|_w \le L_i := (1+\bar a_i)^2(1+\bar b_i)^3(1+\bar b_{3-i})^4M^4$. Evaluating \eqref{eq:unit} at $Q$ therefore bounds $\max(\nw{\varpi_i^2}, \nw{u_i})$ below by $\bw(M^4)^{-1}$ at finite places and by $L_i^{-d_w}$ at archimedean places, and the coordinate bounds above bound it above by $\bw(M^4)$ at finite places and by $L_i^{d_w}$ at archimedean places. Each of the two resulting bounds carries the factor $\frac12$, so $|\lambda_{A,w}(Q) + \log\nw{\ell_j(Q)}|$ is at most $\frac12\log\bw(L_1L_2)$ at archimedean places and $\log\bw(M^4)$ at finite places. Since $L_1L_2 \le N_A(M)^2$ and $M^4 \mid N_A(M)$, it is at most $\log\bw(N_A(M))$. Since $N_K(M) \mid N_A(M)$, the three local heights have the common modulus $N_A(M)$. \qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}